\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[hmargin=30mm,vmargin=29mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[pagebackref,hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Classification of compact hyper-Kähler fourfolds, II},
  pdfauthor={Buer Baji},
  pdfkeywords={hyper-Kähler fourfold, second Betti number, trianalytic surface, volume of a cohomology class}}
\setlist[enumerate,1]{label=\textup{(\alph*)},ref=\textup{(\alph*)},leftmargin=*,itemsep=.18em,topsep=.3em}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{notation}[theorem]{Notation}

\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\cO}{\mathcal O}
\newcommand{\cR}{\mathcal R}
\newcommand{\cB}{\mathcal B}
\newcommand{\cI}{\mathcal I}
\newcommand{\cK}{\mathcal K}
\newcommand{\cT}{\mathcal T}

\newcommand{\fw}{\mathfrak w}
\newcommand{\fv}{\mathfrak v}
\newcommand{\fn}{\mathfrak n}
\newcommand{\fz}{\mathfrak z}
\newcommand{\RHom}{\mathbf R\mathcal{H}\!\mathit{om}}
\newcommand{\cHom}{\mathcal{H}\!\mathit{om}}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Hol}{Hol}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Kum}{Kum}

\DeclareMathOperator{\At}{At}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\td}{td}
\DeclareMathOperator{\Bl}{Bl}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\Reg}{Reg}
\DeclareMathOperator{\spn}{span}

\title{Classification of compact hyper-K\"ahler fourfolds, II}
\author{Buer Baji}
\address{Qiuzheng College, Tsinhua University}
\email{buerbajimath@gmail.com}
\date{}

\begin{document}
\begin{abstract}
We show that every compact hyper-K\"ahler fourfold $X$ satisfies $b_2(X)\geq 5$. Combining with our previous result, this implies $X$ is deformation equivalent either to the Hilbert square of a K3 surface or to a generalized Kummer fourfold.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}
In this section, we state the main results of this paper (Theorem~\ref{thm:main} and Corollary~\ref{cor:classification}), and we explain the strategy of the proof.

\subsection{Main results}
A \emph{compact hyper-K\"ahler manifold} is a simply connected compact K\"ahler manifold $X$ such that $H^0(X,\Omega_X^2)=\CC\sigma$ for a holomorphic $2$-form $\sigma$ which is nondegenerate at every point of $X$. For a compact complex manifold $Y$ and $i\in\ZZ_{\ge0}$, we put $b_i(Y):=\dim_\QQ H^i(Y,\QQ)$.

\begin{theorem}\label{thm:main}
Let $X$ be a compact hyper-K\"ahler fourfold. Then $b_2(X)\ge5+b_3(X)/4$. In particular, $b_2(X)\ge5$.
\end{theorem}

For a smooth projective surface $S$ and $n\in\ZZ_{\ge1}$, let $S^{[n]}$ be the Hilbert scheme of length-$n$ subschemes of $S$. For an abelian surface $S$, let $\Sigma_S\colon S^{[3]}\to S$ be the composite of the Hilbert--Chow morphism $S^{[3]}\to S^{(3)}$ with the addition morphism $S^{(3)}\to S$, and put $\Kum_2(S):=\Sigma_S^{-1}(0)$. By \cite[\S\S6--7]{Bea83}, $S^{[2]}$ for a K3 surface $S$ and $\Kum_2(S)$ for an abelian surface $S$ are compact hyper-K\"ahler fourfolds. Two compact complex manifolds are \emph{deformation equivalent} if they are connected by a finite chain of smooth proper holomorphic families over connected complex manifolds. A compact hyper-K\"ahler fourfold $X$ is \emph{of $\mathrm{K3}^{[2]}$-type} (resp.\ \emph{of $\Kum^{[2]}$-type}, also called \emph{of generalized Kummer type}) if $X$ is deformation equivalent to $S^{[2]}$ for a K3 surface $S$ (resp.\ to $\Kum_2(S)$ for an abelian surface $S$). Combining Theorem~\ref{thm:main} with \cite[Theorem~1.1]{Baj26}, we obtain the following.

\begin{corollary}\label{cor:classification}
Let $X$ be a compact hyper-K\"ahler fourfold. Then exactly one of the following holds.
\begin{enumerate}
\item $X$ is of $\mathrm{K3}^{[2]}$-type.
\item $X$ is of $\Kum^{[2]}$-type.
\end{enumerate}
\end{corollary}

\subsection{Strategy of the proof}\label{subsec:strategy}
Let $X$ be a compact hyper-K\"ahler fourfold, and put $c_j:=c_j(T_X)$ and $e:=\int_Xc_4$. By Lemmas~\ref{lem:salamon}(b) and~\ref{lem:parity}, $e=48+12b_2(X)-3b_3(X)$ and $e\in12\ZZ$. Hence Theorem~\ref{thm:main} is equivalent to $e\ge108$, i.e.\ to $e>96$. By Lemma~\ref{lem:verbitsky}, $e\ge-135$. Thus it remains to exclude $-135\le e\le96$.

Let $h$ be a K\"ahler class on $X$ with $\int_Xh^4=1$, let $\pi\colon E:=\PP(T_X)\to X$ be the bundle of lines in $T_X$, and put $Z:=c_1(\cO_E(1))$, $H:=\pi^*h$, $B_s:=2H+sZ$ and $f(s):=\vol(B_s)$ for $s\in\RR_{\ge0}$ (Notations~\ref{not:volume} and~\ref{not:E}). We compare two bounds for $\int_0^\infty f(s)\,ds$.
\begin{enumerate}
\item $8\int_0^\infty f(s)\,ds\ge70$ for every compact K\"ahler fourfold $X$ (Proposition~\ref{prop:jet}).
\item $8\int_0^\infty f(s)\,ds<70$ if $e\le96$ (Proposition~\ref{prop:upper}).
\end{enumerate}
The bound (a) follows from the derivative of the volume along the exceptional divisor of $\Bl_\Delta(X\times X)$. For (b), we take $h=[\omega_I]$ for a hyper-K\"ahler metric $g$ on $X$ and a generic induced complex structure $I$ (Notation~\ref{not:structure}). Then every irreducible analytic subset $W\subsetneq X$ of $(X,I)$ with $\dim W>0$ is a trianalytic surface (Lemma~\ref{lem:genericconseq}(b)). For the normalization $i\colon S\to X$ of a trianalytic surface with normal bundle $N$, put $a:=\int_Si^*h^2$ and $k:=\int_Sc_2(N)$ (Definition~\ref{def:invariants}), and let $M:=\int_Xc_2h^2$ (Lemma~\ref{lem:M}). We prove $e(S)+3k\le3Ma$, and $e(S)+5k\le3Ma$ if the restricted holonomy group of the normal connection is abelian (Proposition~\ref{prop:curv} and Corollary~\ref{cor:split-cover}). We prove the double point formula $36a^2-3Ma+e(S)-k=12\sum_{(x,y)}\sin^{-2}\vartheta_{xy}$, where $\vartheta_{xy}$ is the angle between the two branches of $i(S)$ through $i(x)=i(y)$ (Proposition~\ref{prop:double}). If $e\le96$, these relations give $a>169/200$ for every trianalytic K3 surface (Proposition~\ref{prop:area}). Consequently, $B_s$ is K\"ahler for $0<s<u_0:=(20/(3M))^{1/2}$ (Proposition~\ref{prop:globalnef}), and the exceptional divisors of Fujita approximations of $B_s$ for $s>u_0$ give a differential inequality for $f$, which implies (b) (Proposition~\ref{prop:upper}). We prove Theorem~\ref{thm:main} and Corollary~\ref{cor:classification} in Section~\ref{sec:proofs}.

\subsection{Conventions}
Manifolds are connected. For a compact complex manifold $Y$ and a holomorphic vector bundle $V$ on $Y$, $c_j(V)\in H^{2j}(Y,\QQ)$ is the $j$-th Chern class of $V$, and $e(Y):=\int_Yc_{\dim Y}(T_Y)$. We write $p_V\colon\PP(V)\to Y$ for the bundle of lines in $V$, $\cO_{\PP(V)}(-1)\subset p_V^*V$ for the tautological line subbundle, and $Z_V:=c_1(\cO_{\PP(V)}(1))$. For a closed real $(1,1)$-form $\omega$, $[\omega]$ is its cohomology class. For a closed $(1,1)$-current $T$, $\{T\}$ is its cohomology class. For an effective $\RR$-divisor $\Gamma=\sum_im_i\Gamma_i$ with prime divisors $\Gamma_i$ and $m_i\in\RR_{>0}$, $[\Gamma]:=\sum_im_i[\Gamma_i]$, where $[\Gamma_i]$ is the current of integration along $\Gamma_i$, and $\{\Gamma\}:=\{[\Gamma]\}$. For a vector $v$ and a form $\beta$, $\iota_v\beta$ is the contraction, and for vectors $v,w$ we put $\iota_{v\wedge w}:=\iota_w\circ\iota_v$. For a compact K\"ahler manifold $Y$ of dimension $m$, a K\"ahler class $h_Y$ on $Y$ and a torsion free coherent sheaf $\mathcal F\ne0$ on $Y$, put $\mu_{h_Y}(\mathcal F):=\int_Yc_1(\mathcal F)h_Y^{m-1}/\rk\mathcal F$. A holomorphic vector bundle $V$ on $Y$ is \emph{$h_Y$-stable} if $\mu_{h_Y}(\mathcal F)<\mu_{h_Y}(V)$ for every coherent subsheaf $\mathcal F\subset V$ with $0<\rk\mathcal F<\rk V$.

\section{Characteristic numbers}\label{sec:numbers}
In this section, we prove relations between the Betti numbers and the Chern numbers of a compact hyper-K\"ahler fourfold $X$, which reduce Theorem~\ref{thm:main} to the inequality $e(X)>96$ (Lemmas~\ref{lem:salamon} and~\ref{lem:parity}), and we bound $e(X)$ and $\int_Xc_2(T_X)h^2$ for K\"ahler classes $h$.

\begin{notation}\label{not:numbers}
Let $X$ be a compact hyper-K\"ahler fourfold with holomorphic symplectic form $\sigma$. Put $b_i:=b_i(X)$, $h^{p,q}:=\dim_\CC H^q(X,\Omega_X^p)$, $c_j:=c_j(T_X)$ and $e:=e(X)=\int_Xc_4$. The form $\sigma$ induces $T_X\cong\Omega_X^1=T_X^\vee$, hence $c_1=c_3=0$ in $H^*(X,\QQ)$. We use this notation for compact hyper-K\"ahler fourfolds $X$ in Sections~\ref{sec:numbers} and~\ref{sec:hk}--\ref{sec:proofs}.
\end{notation}

\begin{lemma}\label{lem:salamon}
The following hold.
\begin{enumerate}
\item $b_4=46+10b_2-b_3$.
\item $e=48+12b_2-3b_3$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) This is the relation of Salamon \cite{Sal96} for compact hyper-K\"ahler fourfolds.

(b) Since $X$ is simply connected, $b_1=0$, and Poincar\'e duality gives $b_{8-i}=b_i$ for $0\le i\le8$. By the Gauss--Bonnet theorem and (a), $e=\sum_{i=0}^8(-1)^ib_i=2+2b_2-2b_3+b_4=48+12b_2-3b_3$.
\end{proof}
\noindent For the same use of Salamon's relation, see \cite{Gua01}.

\begin{lemma}\label{lem:verbitsky}
One has $e\ge-135$.
\end{lemma}
\begin{proof}
By the theorem of Verbitsky \cite{Ver96}, the cup product $\Sym^2H^2(X,\QQ)\to H^4(X,\QQ)$ is injective, so $b_4\ge b_2(b_2+1)/2$. By Lemma~\ref{lem:salamon}(a), $b_3=46+10b_2-b_4\le46+10b_2-b_2(b_2+1)/2$. Hence Lemma~\ref{lem:salamon}(b) gives $e=48+12b_2-3b_3\ge\frac32b_2^2-\frac{33}2b_2-90=\frac32(b_2-5)(b_2-6)-135$. Since $b_2\in\ZZ$, $(b_2-5)(b_2-6)\ge0$, and hence $e\ge-135$.
\end{proof}
\noindent For a similar argument, see \cite{Gua01}.

\begin{lemma}\label{lem:parity}
One has $e\in12\ZZ$.
\end{lemma}
\begin{proof}
By \cite[Proposition~3]{Bea83}, $\bigoplus_pH^0(X,\Omega_X^p)=\CC[\sigma]$, hence $h^{3,0}=0$ and $b_3=2h^{3,0}+2h^{2,1}=2h^{2,1}$. Since $\sigma$ is nondegenerate, $\sigma\wedge(-)\colon\Omega_X^1\to\Omega_X^3$ is an isomorphism of vector bundles, hence $\sigma\wedge(-)\colon H^{1,2}(X)\to H^{3,2}(X)$ is an isomorphism. By complex conjugation, $\bar\sigma\wedge(-)\colon H^{2,1}(X)\to H^{2,3}(X)$ is an isomorphism. By Serre duality, the pairing $H^{2,1}(X)\times H^{2,3}(X)\to\CC$, $(u,w)\mapsto\int_Xu\wedge w$, is perfect. Hence the pairing $\langle u,v\rangle:=\int_Xu\wedge v\wedge\bar\sigma$ on $H^{2,1}(X)$ is nondegenerate. Since $u\wedge v=-v\wedge u$ for $3$-forms, $\langle-,-\rangle$ is alternating. Hence $h^{2,1}\in2\ZZ$ and $b_3=2h^{2,1}\in4\ZZ$. By Lemma~\ref{lem:salamon}(b), $e=48+12b_2-3b_3\in12\ZZ$.
\end{proof}

\begin{lemma}\label{lem:chern}
Let $\td_X^{1/2}\in H^*(X,\QQ)$ be the square root of the Todd class with constant term $1$, and put $\nu:=\int_X(c_2^2-c_4)$. Then the following hold.
\begin{enumerate}
\item $\td_X^{1/2}=1+\frac1{24}c_2+\frac1{5760}(7c_2^2-4c_4)$.
\item $\int_Xc_2^2=720+e/3$ and $\nu=720-2e/3$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\pm x_1,\pm x_2$ be the Chern roots of $T_X$. Then $c_2=-x_1^2-x_2^2$, $c_4=x_1^2x_2^2$ and $x_1^4+x_2^4=c_2^2-2c_4$. Since $\frac{x}{1-e^{-x}}\cdot\frac{-x}{1-e^{x}}=\bigl(\frac{x/2}{\sinh(x/2)}\bigr)^2$ and $\log\frac{x/2}{\sinh(x/2)}=-\frac{x^2}{24}+\frac{x^4}{2880}+O(x^6)$, we get
\[
 \td_X^{1/2}=\exp\Bigl(\tfrac{c_2}{24}+\tfrac{c_2^2-2c_4}{2880}\Bigr)=1+\tfrac{c_2}{24}+\tfrac{7c_2^2-4c_4}{5760}.
\]
(b) By (a), the degree-$8$ component of $\td_X=(\td_X^{1/2})^2$ is $(3c_2^2-c_4)/720$. By \cite[Proposition~3]{Bea83}, $\chi(X,\cO_X)=h^{0,0}-h^{0,1}+h^{0,2}-h^{0,3}+h^{0,4}=3$. The Hirzebruch--Riemann--Roch theorem gives $3=(3\int_Xc_2^2-e)/720$, i.e.\ $\int_Xc_2^2=720+e/3$, and $\nu=720+e/3-e$.
\end{proof}

\begin{lemma}\label{lem:M}
Let $h\in H^{1,1}(X,\RR)$ be a K\"ahler class with $\int_Xh^4=1$. Then $336-e/9>0$ and $\int_Xc_2h^2=(336-e/9)^{1/2}$.
\end{lemma}
\begin{proof}
By the theorem of Nieper-Wi\ss kirchen \cite{Nie03}, there is $c_X\in\RR$ with $\int_X\td_X^{1/2}e^\alpha=(1+c_Xq_X(\alpha))^2\int_X\td_X^{1/2}$ for every $\alpha\in H^2(X,\RR)$, where $q_X$ is the Beauville--Bogomolov form. Put $M_h:=\int_Xc_2h^2$, $d:=\int_X\td_X^{1/2}=(7\int_Xc_2^2-4e)/5760$ and $c_h:=c_Xq_X(h)$. By Lemma~\ref{lem:chern}(a), for $t\in\RR$,
\[
 d+\tfrac{M_h}{48}t^2+\tfrac1{24}t^4=\int_X\td_X^{1/2}e^{th}=d(1+c_ht^2)^2 .
\]
The coefficient of $t^4$ gives $dc_h^2=1/24$, hence $d\ne0$, and the coefficient of $t^2$ gives $2dc_h=M_h/48$. Hence $M_h^2=(96dc_h)^2=384d$. By Lemma~\ref{lem:chern}(b), $384d=(7\int_Xc_2^2-4e)/15=336-e/9$.

By the theorem of Yau and \cite[Proposition~4]{Bea83}, there is a Ricci-flat K\"ahler metric $g$ with K\"ahler form $\omega\in h$ and holonomy group $\Sp(2)$. Then $(T_X,g)$ is an Einstein--Hermitian vector bundle with factor $0$, and the inequality of L\"ubke \cite[Chapter~IV, Theorem~4.7]{Kob87} gives $\int_X(8c_2-3c_1^2)\wedge\omega^2\ge0$, with equality if and only if $(T_X,g)$ is projectively flat. Since $c_1=0$, $M_h\ge0$. If $M_h=0$, then $(T_X,g)$ is projectively flat with traceless curvature, hence flat, contradicting $\Hol(g)=\Sp(2)$. Hence $M_h>0$, so $336-e/9=M_h^2>0$ and $M_h=(336-e/9)^{1/2}$.
\end{proof}
\noindent For the formula of Nieper-Wi\ss kirchen and its consequences for Chern numbers, see \cite{Nie03}.

\noindent We put $M:=(336-e/9)^{1/2}$. By Lemma~\ref{lem:M}, $M=\int_Xc_2h^2$ for every K\"ahler class $h\in H^{1,1}(X,\RR)$ with $\int_Xh^4=1$.

\begin{corollary}\label{cor:range}
Assume $e\le96$. Then the following hold.
\begin{enumerate}
\item $-135\le e\le96$.
\item $976/3\le M^2\le351$ and $18<M<75/4$.
\item $\nu=6M^2-1296\ge656$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) This follows from Lemma~\ref{lem:verbitsky}.

(b) By the definition of $M$ and (a), $M^2=336-e/9\in[976/3,351]$. Since $18^2=324<976/3$ and $351<(75/4)^2$, we get $18<M<75/4$.

(c) By Lemma~\ref{lem:chern}(b), $\nu=720-2e/3$, and by the definition of $M$, $e=3024-9M^2$. Hence $\nu=6M^2-1296$, and (a) gives $\nu\ge720-64=656$.
\end{proof}

\section{Volumes and the blowup of the diagonal}\label{sec:volume-blowup}
In this section, we recall the results on volumes of real $(1,1)$-classes used in this paper, and we prove that $8\int_0^\infty f(s)\,ds\ge70$ for every compact K\"ahler fourfold (Proposition~\ref{prop:jet}).

\subsection{Volumes of real \texorpdfstring{$(1,1)$}{(1,1)}-classes}
\begin{notation}\label{not:volume}
Let $Y$ be a compact K\"ahler manifold of dimension $n$ with a K\"ahler form $\omega_Y$. A class $\alpha\in H^{1,1}(Y,\RR)$ is \emph{nef} if $\alpha$ lies in the closure of the K\"ahler cone of $Y$, \emph{pseudoeffective} if $\alpha$ contains a closed positive $(1,1)$-current, and \emph{big} if $\alpha$ contains a closed $(1,1)$-current $T$ with $T\ge\epsilon\,\omega_Y$ for some $\epsilon\in\RR_{>0}$. Fix a smooth closed real $(1,1)$-form $\theta\in\alpha$. A closed positive $(1,1)$-current $T_{\min}=\theta+dd^c\varphi_{\min}\in\alpha$ has \emph{minimal singularities} if for every closed positive $(1,1)$-current $\theta+dd^c\varphi\in\alpha$ there is $C\in\RR$ with $\varphi_{\min}\ge\varphi-C$. For closed positive $(1,1)$-currents $T_1,\dots,T_p$ on $Y$, let $\langle T_1\wedge\dots\wedge T_p\rangle$ be their non-pluripolar product \cite[\S1]{BEGZ10}. The \emph{volume} of $\alpha$ is $\vol(\alpha)=\vol_Y(\alpha):=\int_Y\langle T_{\min}^n\rangle$ if $\alpha$ is big and $\vol(\alpha):=0$ otherwise \cite[Definition~1.17]{BEGZ10}.
\end{notation}

\begin{theorem}[\cite{Bou02,BEGZ10}]\label{thm:boucksom}
Let $Y$ be a compact K\"ahler manifold of dimension $n$.
\begin{enumerate}
\item The function $\vol\colon H^{1,1}(Y,\RR)\to\RR_{\ge0}$ is continuous.
\item A class $\alpha\in H^{1,1}(Y,\RR)$ is big if and only if $\vol(\alpha)>0$.
\item If $\alpha\in H^{1,1}(Y,\RR)$ is nef, then $\vol(\alpha)=\int_Y\alpha^n$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $v$ be the volume of \cite{Bou02}, defined on the pseudoeffective cone. By \cite[Definition~1.17 and the remark following it]{BEGZ10}, $\vol(\alpha)=v(\alpha)$ for big $\alpha$. By \cite[Theorem~4.8]{Bou02}, a pseudoeffective class $\alpha$ is big if and only if $v(\alpha)>0$. Hence $\vol=v$ on the pseudoeffective cone.

(a) By \cite[Proposition~4.7]{Bou02}, $v$ is continuous on the pseudoeffective cone. Since the big cone is open, the boundary of the pseudoeffective cone consists of non-big classes, on which $\vol=0$. Since $\vol=0$ on the open complement of the pseudoeffective cone, $\vol$ is continuous on $H^{1,1}(Y,\RR)$.

(b) This follows from $\vol=v$ on the pseudoeffective cone, \cite[Theorem~4.8]{Bou02}, and $\vol=0$ outside the pseudoeffective cone.

(c) This is \cite[Proposition~4.3]{Bou02}.
\end{proof}

\begin{theorem}[{\cite[Proposition~1.19]{BEGZ10}}]\label{thm:fujita}
Let $Y$ be a compact K\"ahler manifold of dimension $n$ and $\alpha\in H^{1,1}(Y,\RR)$ big. For every $\epsilon\in\RR_{>0}$ there are a modification $\mu\colon Y'\to Y$ with $Y'$ a compact K\"ahler manifold, a K\"ahler class $\beta$ on $Y'$ and an effective $\RR$-divisor $\Gamma$ on $Y'$ with $\mu^*\alpha=\beta+\{\Gamma\}$ and $\vol(\alpha)-\epsilon\le\int_{Y'}\beta^n\le\vol(\alpha)$.
\end{theorem}
\begin{proof}
\cite[Proposition~1.19]{BEGZ10} gives $\mu$, $\beta$ and $\Gamma$ with $\vol(\alpha)-\epsilon\le\vol(\beta)\le\vol(\alpha)$, and $\vol(\beta)=\int_{Y'}\beta^n$ by Theorem~\ref{thm:boucksom}(c).
\end{proof}

\begin{theorem}[{\cite[Propositions~1.20 and~1.22]{BEGZ10}}]\label{thm:mass}
Let $Y$ be a compact K\"ahler manifold of dimension $n$ and $T$ a closed positive $(1,1)$-current on $Y$. Then $\int_Y\langle T^n\rangle\le\vol(\{T\})$.
\end{theorem}
\begin{proof}
If $\{T\}$ is not big, then $\langle T^n\rangle=0$ by \cite[Proposition~1.22]{BEGZ10}. If $\{T\}$ is big, then \cite[Proposition~1.20]{BEGZ10} with $T_1=\dots=T_n=T$ and \cite[Definition~1.17]{BEGZ10} give $\int_Y\langle T^n\rangle\le\vol(\{T\})$.
\end{proof}

\begin{theorem}[{\cite[Theorem~1.1 and Corollary~1.2]{Tos26}}]\label{thm:tosatti}
Let $Y$ be a compact K\"ahler manifold of dimension $n$.
\begin{enumerate}
\item For nef classes $\alpha,\beta\in H^{1,1}(Y,\RR)$, $\vol(\alpha-\beta)\ge\int_Y\alpha^n-n\int_Y\alpha^{n-1}\beta$.
\item The function $\vol$ is of class $C^1$ on the cone of big classes.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) This is \cite[Theorem~1.1]{Tos26}. (b) By \cite[Corollary~1.2]{Tos26}, $\vol$ is locally of class $C^{1,1}$ on the cone of big classes.
\end{proof}
\begin{notation}\label{not:restricted}
Let $Y$ be a compact K\"ahler manifold of dimension $n$ with K\"ahler form $\omega_Y$. For $\alpha\in H^{1,1}(Y,\RR)$ big and $\gamma\in H^{1,1}(Y,\RR)$, put $D\!\vol_\alpha(\gamma):=\frac{d}{dt}\big|_{t=0}\vol(\alpha+t\gamma)$ whenever the derivative exists. For a prime divisor $D\subset Y$ and $\delta\in\RR_{>0}$, let $T_\delta$ be a current with minimal singularities in $\alpha+\delta[\omega_Y]$, let $T_\delta|_{\Reg D}$ be its restriction to the regular part $\Reg D$ of $D$, with $T_\delta|_{\Reg D}:=0$ if the local potentials of $T_\delta$ are identically $-\infty$ on $D$, and put $\langle\alpha^{n-1}\rangle|_{Y|D}:=\lim_{\delta\to0^+}\int_{\Reg D}\langle(T_\delta|_{\Reg D})^{n-1}\rangle$ \cite[(1.2)]{Vu23}.
\end{notation}

\begin{theorem}[{\cite[Theorem~1.1]{Vu23}}]\label{thm:vu}
In Notation~\ref{not:restricted}, $D\!\vol_\alpha(\{D\})$ exists and $D\!\vol_\alpha(\{D\})=n\,\langle\alpha^{n-1}\rangle|_{Y|D}$.
\end{theorem}

\begin{theorem}[{\cite[Main Theorem~0.1]{DP04}}]\label{thm:dp}
Let $Y$ be a compact K\"ahler manifold, and let $\mathcal P_Y\subset H^{1,1}(Y,\RR)$ be the set of classes $\alpha$ with $\int_W\alpha^{\dim W}>0$ for every irreducible analytic subset $W\subset Y$ with $\dim W>0$. Then the K\"ahler cone of $Y$ is a connected component of $\mathcal P_Y$.
\end{theorem}

\begin{lemma}\label{lem:restricted}
Let $Y$ be a compact K\"ahler manifold of dimension $n$, $D\subset Y$ a smooth prime divisor and $\alpha\in H^{1,1}(Y,\RR)$ big. Then $\langle\alpha^{n-1}\rangle|_{Y|D}\le\vol_D(\alpha|_D)$.
\end{lemma}
\begin{proof}
Let $\delta\in\RR_{>0}$ and let $T_\delta$ be as in Notation~\ref{not:restricted}; since $D$ is smooth, $\Reg D=D$. If $T_\delta|_D\ne0$, then $T_\delta|_D$ is a closed positive $(1,1)$-current on $D$ in the class $(\alpha+\delta[\omega_Y])|_D$, and Theorem~\ref{thm:mass} on $D$ gives $\int_D\langle(T_\delta|_D)^{n-1}\rangle\le\vol_D((\alpha+\delta[\omega_Y])|_D)$. By Theorem~\ref{thm:boucksom}(a) on $D$, the right hand side tends to $\vol_D(\alpha|_D)$ for $\delta\to0^+$.
\end{proof}

\begin{lemma}\label{lem:vol-monotone}
Let $\mu\colon Y'\to Y$ be a modification of compact K\"ahler manifolds of dimension $n$, $\alpha\in H^{1,1}(Y,\RR)$, $\beta\in H^{1,1}(Y',\RR)$ and $\Gamma$ an effective $\RR$-divisor on $Y'$. Then $\vol_Y(\alpha)\ge\vol_{Y'}(\mu^*\alpha)$ and $\vol_{Y'}(\beta+\{\Gamma\})\ge\vol_{Y'}(\beta)$.
\end{lemma}
\begin{proof}
Non-pluripolar products put no mass on pluripolar subsets, in particular on proper analytic subsets \cite[\S1.2]{BEGZ10}, and they are local in the plurifine topology \cite[Proposition~1.4]{BEGZ10}. Let $T$ be a current with minimal singularities in $\mu^*\alpha$, assuming $\mu^*\alpha$ big. Then $\mu_*T$ is a closed positive $(1,1)$-current in $\mu_*\mu^*\alpha=\alpha$, and $\mu$ is biholomorphic over the complement of a proper analytic subset of $Y$. Hence $\int_Y\langle(\mu_*T)^n\rangle=\int_{Y'}\langle T^n\rangle=\vol(\mu^*\alpha)$, and Theorem~\ref{thm:mass} gives $\vol(\alpha)\ge\vol(\mu^*\alpha)$. Similarly, if $T$ has minimal singularities in a big class $\beta$, then $T+[\Gamma]\in\beta+\{\Gamma\}$ and $\langle(T+[\Gamma])^n\rangle=\langle T^n\rangle$, since both put no mass on $\operatorname{Supp}\Gamma$ and agree on $Y'\setminus\operatorname{Supp}\Gamma$. Theorem~\ref{thm:mass} gives $\vol(\beta+\{\Gamma\})\ge\vol(\beta)$.
\end{proof}

\subsection{The lower bound}
\begin{notation}\label{not:E}
Let $X$ be a compact K\"ahler fourfold and $h\in H^{1,1}(X,\RR)$ a K\"ahler class with $\int_Xh^4=1$. Let $\pi:=p_{T_X}\colon E:=\PP(T_X)\to X$, and put $Z:=Z_{T_X}$ and $H:=\pi^*h$. For $s\in\RR$ put $B_s:=2H+sZ$, and for $s\in\RR_{\ge0}$ put $f(s):=\vol_E(B_s)$.
By Theorem~\ref{thm:boucksom}(a), $f$ is continuous, and $\int_0^\infty f(s)\,ds\in[0,\infty]$ is defined.
\end{notation}

\begin{proposition}\label{prop:jet}
In Notation~\ref{not:E}, $8\int_0^\infty f(s)\,ds\ge70$.
\end{proposition}
\begin{proof}
Let $\Delta\subset X\times X$ be the diagonal, $p\colon Y:=\Bl_\Delta(X\times X)\to X\times X$ the blowup, and $D:=p^{-1}(\Delta)$ the exceptional divisor. Then $Y$ is a compact K\"ahler manifold of dimension $8$, $D\cong\PP(N_{\Delta/X\times X})=\PP(T_X)=E$ is a smooth prime divisor, and $\cO_Y(D)|_D\cong\cO_E(-1)$, i.e.\ $\{D\}|_D=-Z$. Put $A:=p^*(\pr_1^*h+\pr_2^*h)$. Since $\pr_1\circ p|_D=\pr_2\circ p|_D=\pi$, we have $A|_D=2H$ and $(A-s\{D\})|_D=B_s$ for every $s\in\RR_{\ge0}$.
The class $A$ is nef and $\int_YA^8=\int_{X\times X}(\pr_1^*h+\pr_2^*h)^8=\binom84(\int_Xh^4)^2=70$. By Theorem~\ref{thm:boucksom}, $A$ is big and $\vol(A)=70$.

Put $V_A(s):=\vol_Y(A-s\{D\})$. Let $\omega_Y$ be a K\"ahler form on $Y$. Since pseudoeffective classes have nonnegative intersection with $\omega_Y^7$ and $\int_Y\{D\}\wedge\omega_Y^7>0$, the class $A-s\{D\}$ is not pseudoeffective for $s>s_1:=\int_YA\wedge\omega_Y^7/\int_Y\{D\}\wedge\omega_Y^7$. Since the big cone is open and convex and $A$ is big, there is $s_*\in(0,s_1]$ such that $A-s\{D\}$ is big if and only if $0\le s<s_*$. By Theorem~\ref{thm:boucksom}, $V_A$ is continuous, $V_A(0)=70$ and $V_A(s)=0$ for $s\ge s_*$. By Theorems~\ref{thm:tosatti}(b) and~\ref{thm:vu} and Lemma~\ref{lem:restricted}, for $0\le s<s_*$,
\[
 -V_A'(s)=8\,\langle(A-s\{D\})^7\rangle|_{Y|D}\le8\vol_D((A-s\{D\})|_D)=8f(s).
\]
For $\delta\in(0,s_*)$, integration over $[0,s_*-\delta]$ gives $70-V_A(s_*-\delta)\le8\int_0^{s_*}f(s)\,ds$. Letting $\delta\to0^+$ gives $70\le8\int_0^{s_*}f(s)\,ds\le8\int_0^\infty f(s)\,ds$.
\end{proof}
\noindent For the derivative of the volume along a prime divisor in the projective case, see \cite[Corollary~C]{BFJ09}.

\section{Hyper-K\"ahler metrics and trianalytic surfaces}\label{sec:hk}
In this section, $X$ is a compact hyper-K\"ahler fourfold. We fix a hyper-K\"ahler metric on $X$, we choose a projective and a generic induced complex structure, and we describe the normalizations of the trianalytic surfaces in $X$.

\subsection{Induced complex structures}
\begin{notation}\label{not:hk}
Let $I_1$ be the complex structure of $X$. By the theorem of Yau and \cite[Proposition~4 and \S4]{Bea83}, there are a Ricci-flat K\"ahler metric $g$ on $(X,I_1)$ with holonomy group $\Sp(2)$ and complex structures $I_2,I_3$ on $X$ with $I_1I_2=-I_2I_1=I_3$ which are parallel for the Levi-Civita connection $\nabla$ of $g$. For $\xi=(x_1,x_2,x_3)\in S^2\subset\RR^3$ put $I_\xi:=x_1I_1+x_2I_2+x_3I_3$ and $\omega_\xi:=g(I_\xi-,-)$. Then $g$ is a K\"ahler metric on $(X,I_\xi)$ with K\"ahler form $\omega_\xi$, and for every oriented orthonormal basis $(\xi,\xi',\xi'')$ of $\RR^3$ the form $\omega_{\xi'}+\sqrt{-1}\,\omega_{\xi''}$ is a holomorphic symplectic form on $(X,I_\xi)$ \cite[\S4]{Bea83}; hence $(X,I_\xi)$ is a compact hyper-K\"ahler fourfold. The volume form of $g$ is $\omega_\xi^4/4!$ for every $\xi\in S^2$, and we normalize $g$ by $\int_X\omega_\xi^4=1$. Let $\Sp(1):=\{t_0+\sum_{j=1}^3t_jI_j:\sum_{j=0}^3t_j^2=1\}$. Its elements are $\nabla$-parallel isometries of $(T_X,g)$, and $\gamma\in\Sp(1)$ acts on differential forms by $(\gamma_*\beta)(v_1,\dots,v_r):=\beta(\gamma^{-1}v_1,\dots,\gamma^{-1}v_r)$.
\end{notation}

\begin{lemma}\label{lem:sp1}
In Notation~\ref{not:hk}, the following hold.
\begin{enumerate}
\item For $\gamma\in\Sp(1)$, $\gamma_*$ commutes with $d$ and $\wedge$ and preserves $\int_X$. Hence $\gamma_*$ acts on $H^*(X,\RR)$ by algebra automorphisms preserving $\int_X$.
\item Let $\xi\in S^2$ and $\alpha\in H^{2p}(X,\RR)$. Then $\gamma_*\alpha=\alpha$ for every $\gamma\in\{\cos t+\sin t\,I_\xi:t\in\RR\}$ if and only if $\alpha\in H^{p,p}(X,I_\xi)$. Hence $\alpha$ is $\Sp(1)$-invariant if and only if $\alpha\in H^{p,p}(X,I_\xi)$ for every $\xi\in S^2$.
\item If $\xi,\xi'\in S^2$ and $\xi\perp\xi'$, then $(I_{\xi'})_*[\omega_\xi]=-[\omega_\xi]$.
\item For $\xi\in S^2$ and $j\in\ZZ_{\ge0}$, $c_j(T_X,I_\xi)=c_j(T_X,I_1)$, and this class is $\Sp(1)$-invariant.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $\gamma$ is $\nabla$-parallel, $\gamma_*$ commutes with $\nabla$. Since $\nabla$ is torsion free, $d$ is the alternation of $\nabla$, hence $\gamma_*d=d\gamma_*$. The map $\gamma_*$ is an algebra automorphism of the algebra of forms, and $\gamma_*$ preserves the volume form of $g$ because $\gamma$ is an isometry and $\Sp(1)$ is connected.

(b) Let $\gamma_t:=\cos t+\sin t\,I_\xi$. Since $\gamma_t^{-1}$ acts on $T^{1,0}_{I_\xi}X$ by $e^{-\sqrt{-1}t}$ and on $T^{0,1}_{I_\xi}X$ by $e^{\sqrt{-1}t}$, $(\gamma_t)_*$ acts on forms of type $(p,q)$ for $I_\xi$ by $e^{\sqrt{-1}(q-p)t}$. Since $\gamma_t$ is an orientation preserving isometry, $(\gamma_t)_*$ commutes with the Hodge star operator of $g$; by (a), it commutes with $d$ and $d^*$, hence with the Laplacian $\Delta=dd^*+d^*d$. Since harmonic forms represent $H^{p,q}(X,I_\xi)$, $(\gamma_t)_*$ acts on $H^{p,q}(X,I_\xi)$ by $e^{\sqrt{-1}(q-p)t}$. This proves the first assertion. The second follows since the subgroups $\{\gamma_t\}$, $\xi\in S^2$, generate $\Sp(1)$.

(c) Since $I_\xi I_{\xi'}=-I_{\xi'}I_\xi$, we have $I_{\xi'}I_\xi I_{\xi'}^{-1}=-I_\xi$, hence $(I_{\xi'})_*\omega_\xi(v,w)=g(I_\xi I_{\xi'}^{-1}v,I_{\xi'}^{-1}w)=g(I_{\xi'}I_\xi I_{\xi'}^{-1}v,w)=-\omega_\xi(v,w)$.

(d) The complex vector bundles $(T_X,I_\xi)$, $\xi\in S^2$, form a continuous family over the connected space $S^2$, hence $c_j(T_X,I_\xi)$ does not depend on $\xi$. Since $c_j(T_X,I_\xi)\in H^{j,j}(X,I_\xi)$ for every $\xi$, (b) gives the $\Sp(1)$-invariance.
\end{proof}
\noindent For the action of $\Sp(1)$ on the cohomology of a hyper-K\"ahler manifold, see \cite{Ver96}.

\begin{definition}\label{def:trianalytic}
A closed subset $T\subset X$ is \emph{trianalytic} if $T$ is an analytic subset of $(X,I_\xi)$ for every $\xi\in S^2$. A \emph{trianalytic surface} is an irreducible trianalytic subset $T\subset X$ with $\dim_\CC T=2$.
\end{definition}

\begin{lemma}\label{lem:projective}
There is $\xi_0\in S^2$ such that $(X,I_{\xi_0})$ is projective.
\end{lemma}
\begin{proof}
Let $q_X$ be the Beauville--Bogomolov form on $H^2(X,\RR)$, and let $W\subset H^2(X,\RR)$ be the span of the classes $[\omega_\xi]$, $\xi\in S^2$; it has the basis $[\omega_{(1,0,0)}],[\omega_{(0,1,0)}],[\omega_{(0,0,1)}]$. By \cite[Th\'eor\`eme~5]{Bea83} and its proof, $q_X$ has signature $(3,b_2(X)-3)$, and for every $\xi\in S^2$ we have $q_X(u)=0$ for $u\in H^{2,0}(X,I_\xi)$, $q_X(u,v)=0$ for $u\in H^{2,0}(X,I_\xi)$ and $v\in H^{1,1}(X,I_\xi)$, and $q_X(v)>0$ for K\"ahler classes $v$ on $(X,I_\xi)$. For an oriented orthonormal basis $(\xi,\xi',\xi'')$ of $\RR^3$, we have $[\omega_{\xi'}]+\sqrt{-1}[\omega_{\xi''}]\in H^{2,0}(X,I_\xi)$ and $[\omega_\xi]\in H^{1,1}(X,I_\xi)$; hence $q_X([\omega_{\xi'}])=q_X([\omega_{\xi''}])$ and $q_X([\omega_\xi],[\omega_{\xi'}])=q_X([\omega_\xi],[\omega_{\xi''}])=q_X([\omega_{\xi'}],[\omega_{\xi''}])=0$. Hence $q_X|_W$ is a positive multiple of the standard form in the above basis, and $q_X$ is negative definite on the $q_X$-orthogonal complement $W^\perp$ of $W$. The open cone $\{x\in H^2(X,\RR):q_X(x)>0\}$ is nonempty and $H^2(X,\QQ)$ is dense in $H^2(X,\RR)$, so the cone contains the image $x$ of a class in $H^2(X,\ZZ)$. Write $x=x_W+x_\perp$ with $x_W\in W$ and $x_\perp\in W^\perp$. Since $q_X(x)>0\ge q_X(x_\perp)$, we have $x_W\ne0$; let $\xi_0\in S^2$ with $x_W\in\RR_{>0}[\omega_{\xi_0}]$. For an oriented orthonormal basis $(\xi_0,\xi',\xi'')$, $(H^{2,0}\oplus H^{0,2})(X,I_{\xi_0})\cap H^2(X,\RR)=\spn_\RR\{[\omega_{\xi'}],[\omega_{\xi''}]\}$, which is $q_X$-orthogonal to $x$. Hence $x\in H^{1,1}(X,I_{\xi_0})\cap H^2(X,\ZZ)$ and $q_X(x)>0$, so $(X,I_{\xi_0})$ is projective by \cite[Theorem~3.11]{Huy99} and its erratum.
\end{proof}

\begin{lemma}\label{lem:generic}
There is $\xi_1\in S^2$ such that the following hold.
\begin{enumerate}
\item Every compact analytic subset of $(X,I_{\xi_1})$ is trianalytic.
\item For $0\le p\le4$, every $\alpha\in H^{2p}(X,\QQ)\cap H^{p,p}(X,I_{\xi_1})$ is $\Sp(1)$-invariant.
\end{enumerate}
\end{lemma}
\begin{proof}
By \cite[Theorem~1.2]{Ver04}, there is a countable set $S_0\subset S^2$ such that (a) holds for every $\xi_1\in S^2\setminus S_0$. For $A$ in the Lie algebra $\mathfrak{sp}(1)=\spn_\RR\{I_1,I_2,I_3\}$ of $\Sp(1)$, let $A_\sharp\in\operatorname{End}H^*(X,\RR)$ be the derivative at $t=0$ of $t\mapsto(\exp(tA))_*$; then $A\mapsto A_\sharp$ is linear. Since $\exp(tI_\xi)=\cos t+\sin t\,I_\xi$, Lemma~\ref{lem:sp1}(b) shows that $\alpha\in H^{2p}(X,\RR)$ lies in $H^{p,p}(X,I_\xi)$ if and only if $(I_\xi)_\sharp\alpha=0$. For $\alpha\in H^{2p}(X,\QQ)$ which is not $\Sp(1)$-invariant, the kernel $K_\alpha$ of the linear map $\RR^3\to H^{2p}(X,\RR)$, $\xi\mapsto(I_\xi)_\sharp\alpha$, is a proper linear subspace, so $\Sigma_\alpha:=S^2\cap K_\alpha$ is closed and nowhere dense in $S^2$. Since $H^*(X,\QQ)$ and $S_0$ are countable, the Baire category theorem gives $\xi_1\in S^2\setminus(S_0\cup\bigcup_\alpha\Sigma_\alpha)$, and (b) holds for $\xi_1$.
\end{proof}

\begin{notation}\label{not:structure}
Let $\xi\in S^2$, and choose $\xi',\xi''\in S^2$ such that $(\xi,\xi',\xi'')$ is an oriented orthonormal basis of $\RR^3$. Put $I:=I_\xi$, $J:=I_{\xi'}$, $K:=I_{\xi''}$, $\omega_I:=\omega_\xi$, $\omega_J:=\omega_{\xi'}$, $\omega_K:=\omega_{\xi''}$, $h:=[\omega_I]$, $\sigma:=\omega_J+\sqrt{-1}\,\omega_K$ and $\Omega:=\sigma^2/2$. Then $\int_Xh^4=1$, $\sigma$ is a holomorphic symplectic form on $(X,I)$ and $\Omega\in H^0(X,\omega_{(X,I)})$. Let $\Pi\in H^0(X,\Lambda^2T_{(X,I)})$ be the bivector dual to $\sigma$: if $(e_1,\dots,e_4)$ is a local frame of $T^{1,0}X$ with dual frame $(e^1,\dots,e^4)$ and $\sigma=e^1\wedge e^2+e^3\wedge e^4$, then $\Pi=e_1\wedge e_2+e_3\wedge e_4$. In a general frame we write $\sigma=\frac12\sum_{r,t}\sigma_{rt}e^r\wedge e^t$ and $\Pi=\frac12\sum_{r,t}\Pi^{rt}e_r\wedge e_t$; then $\sum_t\Pi^{rt}\sigma_{ts}=-\delta_{rs}$. With $\iota_{v\wedge w}=\iota_w\circ\iota_v$ and $\iota_{\Pi^2}:=\iota_\Pi\circ\iota_\Pi$, we have $\iota_\Pi\sigma=2$, $\iota_\Pi\Omega=\sigma$ and $\iota_{\Pi^2}\Omega=2$. By Lemma~\ref{lem:sp1}(d), $c_j(T_X,I)=c_j$ for every $j$, and Lemma~\ref{lem:M} applied to $(X,I)$ gives $M=\int_Xc_2h^2$. In Section~\ref{sec:double} we take $\xi=\xi_0$ of Lemma~\ref{lem:projective}, and in Sections~\ref{sec:nef} and~\ref{sec:upper} we take $\xi=\xi_1$ of Lemma~\ref{lem:generic}. The results of Sections~\ref{sec:curvature} and~\ref{sec:area} hold for every $\xi\in S^2$.
\end{notation}

\begin{lemma}\label{lem:volforms}
In Notation~\ref{not:structure}, the following hold.
\begin{enumerate}
\item $\int_X\omega_J^2\wedge\omega_K^2=1/3$ and $\int_X\Omega\wedge\bar\sigma^2=4/3$.
\item $\int_Xc_2\wedge\sigma\wedge\bar\sigma=2M$.
\item For every form $\beta$ of type $(2,r)$ on $(X,I)$, $\Omega\wedge\iota_\Pi\beta=\sigma\wedge\beta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $t\in\RR$, $\cos t\,\omega_J+\sin t\,\omega_K$ is the K\"ahler form of $\cos t\,J+\sin t\,K$, so $\int_X(\cos t\,\omega_J+\sin t\,\omega_K)^4=1$. Adding the identities for $t$ and $-t$ and using $\cos^4t+\sin^4t=1-2\cos^2t\sin^2t$ gives $6\cos^2t\sin^2t\int_X\omega_J^2\omega_K^2=2\cos^2t\sin^2t$, i.e.\ $\int_X\omega_J^2\omega_K^2=1/3$. Since $\sigma\wedge\bar\sigma=\omega_J^2+\omega_K^2$, we get $\int_X\Omega\wedge\bar\sigma^2=\frac12\int_X(\omega_J^2+\omega_K^2)^2=\frac12(1+\frac23+1)=\frac43$.

(b) Since $[\omega_J]$ is a K\"ahler class on the compact hyper-K\"ahler fourfold $(X,J)$ with $\int_X\omega_J^4=1$, and $c_2(T_X,J)=c_2$ by Lemma~\ref{lem:sp1}(d), Lemma~\ref{lem:M} gives $\int_Xc_2\omega_J^2=M$. Similarly $\int_Xc_2\omega_K^2=M$, and $\sigma\wedge\bar\sigma=\omega_J^2+\omega_K^2$.

(c) In a frame with $\sigma=e^1\wedge e^2+e^3\wedge e^4$, both sides are linear in $\beta$. For $\beta=e^a\wedge e^b\wedge\gamma$ with $a<b$ and $\gamma$ of type $(0,r)$, $\iota_\Pi\beta=\gamma$ if $(a,b)\in\{(1,2),(3,4)\}$ and $\iota_\Pi\beta=0$ otherwise; in both cases $\Omega\wedge\iota_\Pi\beta=e^1\wedge e^2\wedge e^3\wedge e^4\wedge\iota_\Pi\beta=\sigma\wedge\beta$.
\end{proof}

\subsection{Trianalytic immersions}
\begin{definition}\label{def:immersion}
A \emph{trianalytic immersion} is an immersion $i\colon S\to X$ of a compact connected real $4$-manifold $S$ together with complex structures $I^S_\xi$ on $S$, $\xi\in S^2$, such that $i\colon(S,I^S_\xi)\to(X,I_\xi)$ is holomorphic for every $\xi\in S^2$. For a trianalytic immersion we put $T_S:=di(TS)\subset i^*T_X$ and $N:=T_S^{\perp}\subset i^*T_X$, the orthogonal complement with respect to $i^*g$.
\end{definition}

\begin{proposition}[{\cite[Theorem~1.2]{SV15}}]\label{prop:normalization}
Let $T\subset X$ be a trianalytic surface, $\xi\in S^2$, and $i\colon S\to(X,I_\xi)$ the normalization of $T$. Then $S$ is smooth and $i$ is a trianalytic immersion, and $i^*g$ is a hyper-K\"ahler metric on $S$.
\end{proposition}
\noindent In Proposition~\ref{prop:normalization}, for every $\xi'\in S^2$ the map $i\colon(S,I^S_{\xi'})\to(X,I_{\xi'})$ is finite, holomorphic and an isomorphism over a dense open subset of $T$, and $S$ is smooth; hence it is the normalization of $T\subset(X,I_{\xi'})$. We call $i$ the \emph{normalization} of $T$.

\begin{lemma}\label{lem:immersion}
Let $i\colon S\to X$ be a trianalytic immersion. Then the following hold.
\begin{enumerate}
\item The subbundles $T_S$ and $N$ are $I_\xi$-invariant for every $\xi\in S^2$, $\sigma(T_S,N)=0$, and $\sigma|_{T_S}$ and $\sigma|_N$ are nondegenerate.
\item The second fundamental form of $i$ vanishes, and $i^*T_X=T_S\oplus N$ is a $\nabla$-parallel decomposition. The induced connection $\nabla^N$ on $N$ is the Chern connection of $(N,i^*g)$ for every $I_\xi$, and its curvature $R_N$ is of type $(1,1)$ for every $I^S_\xi$.
\item The metric $i^*g$ is hyper-K\"ahler, $\sigma_S:=i^*\sigma$ is a holomorphic symplectic form on $(S,I^S_\xi)$, $(S,I^S_\xi)$ is a K3 surface or a complex torus, and $e(S)\in\{24,0\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $i$ is $I_\xi$-holomorphic, $T_S$ is $I_\xi$-invariant; since $I_\xi$ is $g$-orthogonal, $N$ is $I_\xi$-invariant. For $v\in T_S$ and $w\in N$, $\sigma(v,w)=g(Jv,w)+\sqrt{-1}\,g(Kv,w)=0$, since $Jv,Kv\in T_S$. For $0\ne v\in T_S$ we have $Jv\in T_S$ and $\sigma(v,Jv)=g(Jv,Jv)+\sqrt{-1}\,g(Kv,Jv)=|v|^2\ne0$, since $g(Kv,Jv)=-g(Iv,v)=0$. The same argument applies to $N$.

(b) Let $\mathrm{II}$ be the second fundamental form. It is symmetric, and $\mathrm{II}(I_\xi v,w)=I_\xi\mathrm{II}(v,w)$ for $v,w\in T_S$, since $(S,I^S_\xi)\to(X,I_\xi)$ is a K\"ahler immersion. Hence $\mathrm{II}(Iv,Jw)=IJ\,\mathrm{II}(v,w)$ and $\mathrm{II}(Iv,Jw)=\mathrm{II}(Jw,Iv)=JI\,\mathrm{II}(v,w)$, so $2K\mathrm{II}=(IJ-JI)\mathrm{II}=0$ and $\mathrm{II}=0$. By the Gauss formula, $T_S$ is $\nabla$-parallel, hence so is $N$. Since $I_\xi$ is $\nabla$-parallel, $\nabla^N$ is a Hermitian connection on $(N,I_\xi)$; since $N\cong i^*T_X/T_S$ is a holomorphic quotient and $\nabla$ is the Chern connection of $(T_X,g,I_\xi)$, $\nabla^N$ is the Chern connection of $(N,I_\xi)$. The curvature of a Chern connection is of type $(1,1)$.

(c) The metric $i^*g$ is K\"ahler for every $I^S_\xi$, and $I^S_\xi$ satisfy the quaternionic relations, so $i^*g$ is hyper-K\"ahler. By (a), $\sigma_S$ is nondegenerate, so $K_{(S,I^S_\xi)}$ is trivial. A compact K\"ahler surface with trivial canonical bundle is a K3 surface or a complex torus, with $e(S)=24$ or $e(S)=0$.
\end{proof}

\begin{definition}\label{def:invariants}
Let $i\colon S\to X$ be a trianalytic immersion. Let $dV_S$ be the volume form of $i^*g$ for the orientation induced by $I^S_\xi$; by continuity, it does not depend on $\xi\in S^2$. In Notation~\ref{not:structure} put $a:=\int_Si^*h^2$ and $k:=\int_Sc_2(N)$, where $c_2(N)$ is taken with respect to $I_\xi$, and let $e(S)=\int_Sc_2(T_S)$ be the topological Euler characteristic of $S$.
\end{definition}

\begin{lemma}\label{lem:invariants}
Let $i\colon S\to X$ be a trianalytic immersion. Then the following hold.
\begin{enumerate}
\item $i^*\omega_{\xi'}^2=2\,dV_S$ for every $\xi'\in S^2$, and $\sigma_S\wedge\bar\sigma_S=4\,dV_S$.
\item $a=2\int_SdV_S>0$, $\int_S\sigma_S\wedge\bar\sigma_S=2a$, and $a$ and $k$ do not depend on $\xi$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:immersion}(c), $i^*\omega_{\xi'}$ is the K\"ahler form of the K\"ahler metric $i^*g$ on the surface $(S,I^S_{\xi'})$, hence $i^*\omega_{\xi'}^2=2\,dV_S$. Since $\omega_J\wedge\omega_K=\omega_K\wedge\omega_J$, we get $\sigma_S\wedge\bar\sigma_S=i^*(\omega_J^2+\omega_K^2)=4\,dV_S$.

(b) The first two assertions follow from (a) with $\xi'=\xi$. The complex vector bundles $(N,I_{\xi'})$, $\xi'\in S^2$, form a continuous family over the connected space $S^2$, hence $k$ does not depend on $\xi$.
\end{proof}

\begin{lemma}\label{lem:holonomy}
Let $i\colon S\to X$ be a trianalytic immersion. Then $\Hol(\nabla^N)$ is contained in a group isomorphic to $\Sp(1)$, and exactly one of the following holds.
\begin{enumerate}
\item[\textup{(N1)}] The identity component $\Hol^0(\nabla^N)$ is isomorphic to $\Sp(1)$.
\item[\textup{(N2)}] There is a finite \'etale cover $j\colon S'\to S$ with $\deg j\le2$, and $\deg j=1$ if $S$ is a K3 surface, such that for every $\xi\in S^2$ there is an orthogonal decomposition $j^*N=L_\xi\oplus L'_\xi$ into $j^*\nabla^N$-parallel $I_\xi$-holomorphic line subbundles, and the form $\sigma$ of Notation~\ref{not:structure} induces $L'_\xi\cong L_\xi^{-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix $y\in S$ and a unit vector $v_0\in N_y$. Since $I,J,K$ are anticommuting isometries, $\HH\to N_y$, $t_0+t_1\mathrm i+t_2\mathrm j+t_3\mathrm k\mapsto(t_0+t_1I+t_2J+t_3K)v_0$, is an isometry of left $\HH$-modules, where $I,J,K$ act on $N_y$ and $\mathrm i,\mathrm j,\mathrm k$ act on $\HH$ by left multiplication. Since $\nabla^N$ commutes with $I,J,K$ and preserves $g$, $\Hol(\nabla^N)$ is contained in the group $G_y\cong\Sp(1)$ of right multiplications by unit quaternions on $N_y\cong\HH$. The connected subgroups of $\Sp(1)$ are $\{1\}$, the maximal tori and $\Sp(1)$. If $\Hol^0(\nabla^N)=G_y$, then for every finite \'etale cover $j$ and every $\xi\in S^2$, $\Hol^0(j^*\nabla^N)=G_y$ acts irreducibly on the complex vector space $(N_y,I_\xi)\cong\CC^2$, so \textup{(N2)} does not hold. Assume $\Hol^0(\nabla^N)\ne G_y$.

If $\Hol^0(\nabla^N)$ is a maximal torus $T_0$, then $\Hol(\nabla^N)$ lies in the normalizer of $T_0$, in which $T_0$ has index two; the homomorphism $\pi_1(S)\to\Hol(\nabla^N)/(\Hol(\nabla^N)\cap T_0)$ defines a cover $j$ with $\deg j\le2$ and $\Hol(j^*\nabla^N)\subset T_0$. If $\Hol^0(\nabla^N)=\{1\}$, then $\Hol(\nabla^N)$ is the image of $\pi_1(S)$, which is trivial for a K3 surface and abelian for a torus; an abelian subgroup of $\Sp(1)$ lies in a maximal torus $T_0$, and we put $j:=\id$. If $S$ is a K3 surface, then $\pi_1(S)=1$ and $j=\id$ in both cases.

Let $T_0=\{\cos t+\sin t\,\eta:t\in\RR\}$ with $\eta$ a unit imaginary quaternion acting from the right, and let $\eta_\xi$ be the unit imaginary quaternion acting from the left as $I_\xi$. The operators $A_\eta\colon v\mapsto v\eta$ and $B_\xi\colon v\mapsto\eta_\xi v$ on $N_y\cong\HH$ are skew-adjoint, $A_\eta B_\xi=B_\xi A_\eta$, $A_\eta^2=B_\xi^2=-1$ and $A_\eta\ne\pm B_\xi$. Hence $C_\xi:=A_\eta B_\xi$ is a self-adjoint involution with $C_\xi\ne\pm1$ and $C_\xi B_\xi=B_\xi C_\xi$. Thus $L_\xi:=\ker(C_\xi+1)=\{v:v\eta=\eta_\xi v\}$ and $L'_\xi:=\ker(C_\xi-1)=\{v:v\eta=-\eta_\xi v\}$ are nonzero orthogonal $B_\xi$-invariant subspaces with $N_y=L_\xi\oplus L'_\xi$, i.e.\ orthogonal $I_\xi$-complex lines. They are preserved by $T_0$, so they define $j^*\nabla^N$-parallel subbundles, which are $I_\xi$-holomorphic since $j^*\nabla^N$ is a Chern connection (Lemma~\ref{lem:immersion}(b)). In Notation~\ref{not:structure}, $\sigma$ vanishes on each line and is nondegenerate on $j^*N$ by Lemma~\ref{lem:immersion}(a); hence it induces $L_\xi\otimes L'_\xi\cong\cO_{S'}$.
\end{proof}

\begin{lemma}\label{lem:doublepoints}
Let $i\colon S\to X$ be the normalization of a trianalytic surface $T$, and put $D_2(S):=\{(x,y)\in S\times S:x\ne y,\ i(x)=i(y)\}$. Then the following hold.
\begin{enumerate}
\item For $(x,y)\in D_2(S)$, the subspaces $T_x:=di(T_xS)$ and $T_y:=di(T_yS)$ of $T_{i(x)}X$ satisfy $T_x\cap T_y=0$ and $T_{i(x)}X=T_x\oplus T_y$.
\item The set $D_2(S)$ is finite and invariant under $(x,y)\mapsto(y,x)$.
\item For $(x,y)\in D_2(S)$ there is a unique $\vartheta_{xy}\in(0,\pi/2]$ with $|\pr_{T_y}v|=\cos\vartheta_{xy}\,|v|$ for every $v\in T_x$, where $\pr_{T_y}$ is the orthogonal projection onto $T_y$. Moreover $\vartheta_{xy}=\vartheta_{yx}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:immersion}(b), the germs of $i(S)$ at $o:=i(x)$ along the branches through $x$ and $y$ are the images under $\exp_o$ of neighbourhoods of $0$ in $T_x$ and $T_y$. If $T_x=T_y$, these germs coincide, and $i$ is not injective over a nonempty open subset of $T$, contradicting the fact that $i$ is the normalization of the irreducible $T$. The subspace $T_x\cap T_y$ is invariant under $I,J,K$, so its real dimension is divisible by $4$; since $T_x\ne T_y$ have real dimension $4$, $T_x\cap T_y=0$ and $T_oX=T_x\oplus T_y$.

(b) By (a), $i\times i$ is transverse to the diagonal of $X\times X$ at every point of $D_2(S)$, so $D_2(S)$ is discrete in $S\times S$. Since $i$ is an immersion, $D_2(S)$ does not accumulate at the diagonal of $S\times S$; hence $D_2(S)$ is compact and discrete, so finite.

(c) Since $T_y$ and $T_y^\perp$ are invariant under $I,J,K$, the map $\pr_{T_y}|_{T_x}\colon T_x\to T_y$ is $\HH$-linear between $\HH$-modules of rank one with invariant metrics, so $|\pr_{T_y}v|=c|v|$ for a constant $c\in[0,1]$. By (a), $c<1$. The adjoint of $\pr_{T_y}|_{T_x}$ is $\pr_{T_x}|_{T_y}$, so $\vartheta_{xy}=\vartheta_{yx}$.
\end{proof}

\begin{lemma}\label{lem:genericconseq}
In Notation~\ref{not:structure}, assume $\xi=\xi_1$. Then the following hold.
\begin{enumerate}
\item Let $l\in\ZZ_{\ge0}$ be odd and let $\alpha\in H^{8-2l}(X,\RR)$ be a real linear combination of classes in $H^*(X,\QQ)\cap H^{*,*}(X,I)$. Then $\int_Xh^l\wedge\alpha=0$.
\item Every irreducible compact analytic subset $W\subset(X,I)$ with $0<\dim W<4$ is a trianalytic surface.
\item Let $i\colon S\to X$ be the normalization of a trianalytic surface and $j\colon S'\to S$ a finite \'etale cover. Then $S'$ contains no compact curve, and $\int_{S'}(i\circ j)^*h\wedge\ell=0$ for every $\ell\in H^2(S',\QQ)\cap H^{1,1}(S')$.
\item For $j\in\ZZ_{\ge1}$, the bundle $\Sym^j\Omega^1_{(X,I)}$ is $h$-stable and $\int_Xc_1(\Sym^j\Omega^1_{(X,I)})h^3=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:generic}(b), $\alpha$ is $\Sp(1)$-invariant. Let $\xi'\in S^2$ with $\xi'\perp\xi$. By Lemma~\ref{lem:sp1}(a),(c), $\int_Xh^l\alpha=\int_X(I_{\xi'})_*(h^l\alpha)=(-1)^l\int_Xh^l\alpha$.

(b) By Lemma~\ref{lem:generic}(a), $W$ is trianalytic. At a smooth point $w$ of $W$, $T_wW$ is invariant under $I,J,K$, so $\dim_\CC W$ is even; hence $\dim_\CC W=2$.

(c) If $C\subset S'$ is a compact curve, then $i(j(C))$ is an irreducible compact analytic subset of $(X,I)$ of dimension one, contradicting (b). For $\ell\in H^2(S',\QQ)\cap H^{1,1}(S')$, $(i\circ j)_*\ell\in H^6(X,\QQ)\cap H^{3,3}(X,I)$, and (a) with $l=1$ gives $\int_{S'}(i\circ j)^*h\wedge\ell=\int_Xh\wedge(i\circ j)_*\ell=0$.

(d) Since $g$ is Ricci-flat, the metric induced by $g$ on $\Sym^j\Omega^1_{(X,I)}$ is Einstein--Hermitian with factor $0$, and its holonomy group $\Sp(2)$ acts irreducibly on $\Sym^j(\CC^4)^\vee$. By \cite[Chapter~V, Theorem~8.3]{Kob87}, an Einstein--Hermitian bundle is an orthogonal direct sum of stable Einstein--Hermitian bundles; the summands are parallel, so there is only one summand. Since $c_1(T_X)=0$, $\int_Xc_1(\Sym^j\Omega^1)h^3=0$.
\end{proof}

\section{Curvature of the normal bundle}\label{sec:curvature}
In this section, we prove that a trianalytic immersion $i\colon S\to X$ satisfies $k\ge0$ and $e(S)+3k\le3Ma$ (Proposition~\ref{prop:curv}), and $e(S)+5k\le3Ma$ if $N$ is the orthogonal sum of two $\nabla^N$-parallel $I$-holomorphic line subbundles (Proposition~\ref{prop:split}) and, more generally, in case (N2) of Lemma~\ref{lem:holonomy} (Corollary~\ref{cor:split-cover}). Throughout this section, $X$ is a compact hyper-K\"ahler fourfold, and we use Notation~\ref{not:structure} for some $\xi\in S^2$.

\subsection{The curvature tensor}
Let $R_\nabla\in A^{1,1}(X,\operatorname{End}T_X)$ be the curvature of the Chern connection $\nabla$ of $(T_X,g,I)$, and put $\Theta:=(2\pi\sqrt{-1})^{-1}R_\nabla$. Since $g$ is Ricci-flat, $\tr\Theta=0$, and by Chern--Weil theory $c_2(\Theta):=-\frac12\tr(\Theta\wedge\Theta)$ is a closed $(2,2)$-form representing $c_2$. For $u\in T^{1,0}X$ let $\Theta_u:=\iota_u\Theta$, a $(0,1)$-form with values in $\operatorname{End}T_X$. In a local frame $(e_1,\dots,e_4)$ of $T^{1,0}X$ with dual frame $(e^r)$, put $\Theta_i:=\Theta_{e_i}$, so that $\Theta=\sum_ie^i\wedge\Theta_i$, and write $\Theta_ie_j=\sum_r\Theta^r_{ij}e_r$.

\begin{lemma}\label{lem:theta}
The $(0,2)$-form $\iota_\Pi c_2(\Theta)$ is $\bar\partial$-closed, and $[\iota_\Pi c_2(\Theta)]=\frac{3M}2[\bar\sigma]$ in $H^{0,2}(X)$.
\end{lemma}
\begin{proof}
Since $\Pi$ is holomorphic and $c_2(\Theta)$ is a $\bar\partial$-closed $(2,2)$-form, $\bar\partial\iota_\Pi c_2(\Theta)=\iota_\Pi\bar\partial c_2(\Theta)=0$. By \cite[Proposition~3]{Bea83}, $H^{0,2}(X)=\CC[\bar\sigma]$; write $[\iota_\Pi c_2(\Theta)]=\mu_0[\bar\sigma]$. For a $(0,1)$-form $\gamma$, $\Omega\wedge\bar\sigma\wedge\bar\partial\gamma=d(\Omega\wedge\bar\sigma\wedge\gamma)$, so $\int_X\Omega\wedge\bar\sigma\wedge\bar\partial\gamma=0$. Hence, by Lemma~\ref{lem:volforms},
\[
 \tfrac43\mu_0=\int_X\Omega\wedge\bar\sigma\wedge\iota_\Pi c_2(\Theta)=\int_X\bar\sigma\wedge\sigma\wedge c_2(\Theta)=2M .
\qedhere\]
\end{proof}

For $u,v,w\in T^{1,0}X$ put $\Phi(u,v,w):=\sigma(w,\Theta_uv)$, a $(0,1)$-form, and $\Phi_{ijl}:=\Phi(e_i,e_j,e_l)$.

\begin{lemma}\label{lem:kapranov}
The following hold.
\begin{enumerate}
\item $\Phi_{ijl}$ is symmetric in $(i,j,l)$; hence $\Phi\in A^{0,1}(X,\Sym^3\Omega^1_X)$. Moreover $\bar\partial\Phi=0$.
\item $\Theta^r_{ij}=-\sum_t\Pi^{rt}\Phi_{ijt}$.
\item For $\mathcal J_{ijkl}:=\sum_{m,n}\Pi^{mn}\Phi_{ijm}\wedge\Phi_{kln}$, the symmetrization of $\mathcal J$ over $(i,j,k,l)$ is a $\bar\partial$-exact $(0,2)$-form with values in $\Sym^4\Omega^1_X$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $g$ is K\"ahler, $\nabla$ is torsion free and $\Theta_uv=\Theta_vu$ \cite[(2.5.4)]{Kap99}. Since $\nabla\sigma=0$, $\sigma(\Theta_uv,w)+\sigma(v,\Theta_uw)=0$, i.e.\ $\sigma(w,\Theta_uv)=\sigma(v,\Theta_uw)$. The Bianchi identity $\bar\partial^\nabla R_\nabla=0$ and $\bar\partial\sigma=0$ give $\bar\partial\Phi=0$ \cite[(2.5.3) and Proposition~5.1.1]{Kap99}. (b) We have $\Phi_{ijt}=\sum_s\sigma_{ts}\Theta^s_{ij}$ and $\sum_t\Pi^{rt}\sigma_{ts}=-\delta_{rs}$. (c) The class of $\Phi$ is the Atiyah class of $T_X$ under $T_X\cong\Omega^1_X$ \cite[(2.5.2) and Proposition~5.1.1]{Kap99}, and (c) is the IHX relation \cite[(5.2.4)]{Kap99}.
\end{proof}

\begin{definition}\label{def:B}
Let $i\colon S\to X$ be a trianalytic immersion. For $(0,1)$-forms $\Phi',\Phi''$ on $S$ with values in $(i^*\Omega^1_X)^{\otimes3}$ put
\[
 \cB(\Phi',\Phi''):=-\frac12\int_S\sigma_S\wedge\sum_{i,j,k,l,m,n}\Pi^{ij}\Pi^{kl}\Pi^{mn}\,\Phi'_{ikm}\wedge\Phi''_{jln},
\]
where the sum is computed in a local frame of $i^*T_X$ and does not depend on it. We write $i^*\Phi$ for the $(0,1)$-form on $S$ with values in $(i^*\Omega^1_X)^{\otimes3}$ obtained by pulling back the form part of $\Phi$.
\end{definition}

\begin{lemma}\label{lem:B3Ma}
Let $i\colon S\to X$ be a trianalytic immersion. Then $\cB(i^*\Phi,i^*\Phi)=3Ma$.
\end{lemma}
\begin{proof}
Since $\Theta\wedge\Theta=-\sum_{i,j}e^i\wedge e^j\wedge\Theta_i\wedge\Theta_j$ and $\iota_\Pi(e^i\wedge e^j\wedge\gamma)=\Pi^{ij}\gamma$ for $(0,2)$-forms $\gamma$, we have $\iota_\Pi c_2(\Theta)=\frac12\sum_{i,j}\Pi^{ij}\tr(\Theta_i\wedge\Theta_j)$. By Lemma~\ref{lem:kapranov}(b) and $\Pi^{nm}=-\Pi^{mn}$,
\[
 \tr(\Theta_i\wedge\Theta_j)=\sum_{r,s,t,u}\Pi^{rt}\Pi^{su}\Phi_{ist}\wedge\Phi_{jur}=-\sum_{k,l,m,n}\Pi^{kl}\Pi^{mn}\Phi_{ikm}\wedge\Phi_{jln}.
\]
Hence $\cB(i^*\Phi,i^*\Phi)=\int_S\sigma_S\wedge i^*\iota_\Pi c_2(\Theta)$. By Lemma~\ref{lem:theta}, $\iota_\Pi c_2(\Theta)=\frac{3M}2\bar\sigma+\bar\partial\gamma$ for a $(0,1)$-form $\gamma$. Since $\sigma_S\wedge i^*\bar\partial\gamma=d(\sigma_S\wedge i^*\gamma)$ on the surface $S$, Lemma~\ref{lem:invariants}(b) gives $\cB(i^*\Phi,i^*\Phi)=\frac{3M}2\int_S\sigma_S\wedge\bar\sigma_S=3Ma$.
\end{proof}
\noindent For the curvature form of the Atiyah class and the IHX relation, see \cite[\S\S1--2 and \S5]{Kap99}.

\subsection{Adapted frames}
\begin{notation}\label{not:adapted}
Let $i\colon S\to X$ be a trianalytic immersion and $s_0\in S$. For a real tangent vector $w$ put $w^{1,0}:=\frac12(w-\sqrt{-1}\,Iw)$. An \emph{adapted frame} at $s_0$ is a basis $(e_1,e_2,e_3,e_4)$ of $T^{1,0}_{i(s_0)}X$ with $e_1=v_1^{1,0}$, $e_2=(Jv_1)^{1,0}$, $e_3=v_3^{1,0}$ and $e_4=(Jv_3)^{1,0}$ for real vectors $v_1\in T_S$ and $v_3\in N$ with $|v_1|=|v_3|=1$. By Lemma~\ref{lem:immersion}(a), adapted frames exist, they are orthogonal with $|e_j|$ independent of $j$, and $\sigma=e^1\wedge e^2+e^3\wedge e^4$, since $\sigma(v_1,Jv_1)=\sigma(v_3,Jv_3)=1$. Put $\epsilon_1=\epsilon_3:=1$, $\epsilon_2=\epsilon_4:=-1$, $\hat1:=2$, $\hat2:=1$, $\hat3:=4$, $\hat4:=3$; then $\sigma_{j\hat j}=\Pi^{j\hat j}=\epsilon_j$ and $\sigma_{jl}=\Pi^{jl}=0$ for $l\ne\hat j$. For $c=(c_1,c_2,c_3)\in\{1,2,3,4\}^3$ put $\hat c:=(\hat c_1,\hat c_2,\hat c_3)$, $\epsilon_c:=\epsilon_{c_1}\epsilon_{c_2}\epsilon_{c_3}$ and $\Phi_c:=\Phi_{c_1c_2c_3}$. Write $\Phi_c=\sum_a\Phi_{c,\bar a}\bar e^a$ at $i(s_0)$ and put $\mathsf T_{c_1c_2c_3l}:=\epsilon_{\hat l}\,\Phi_{c,\overline{\hat l}}$, so that $\Phi_{c,\bar a}=\epsilon_a\mathsf T_{c\hat a}$.
\end{notation}

\begin{lemma}\label{lem:Tsym}
In Notation~\ref{not:adapted}, the following hold at $s_0$.
\begin{enumerate}
\item $\mathsf T_{ijkl}$ is symmetric in $(i,j,k,l)$.
\item $\overline{\mathsf T_{ijkl}}=-\epsilon_i\epsilon_j\epsilon_k\epsilon_l\,\mathsf T_{\hat i\hat j\hat k\hat l}$.
\item For every $c\in\{1,2,3,4\}^3$, $\epsilon_c\,i^*\Phi_c\wedge i^*\Phi_{\hat c}=-(|\mathsf T_{c1}|^2+|\mathsf T_{c2}|^2)\,\bar\sigma_S$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $\Theta_{i\bar a}:=\Theta(e_i,\bar e_a)$, and let $\Theta^r_{j,i\bar a}$ be its matrix coefficients. Then $\mathsf T_{ijkl}=\epsilon_{\hat l}\sigma(e_k,\Theta_{i\overline{\hat l}}e_j)=\epsilon_{\hat l}\epsilon_k\Theta^{\hat k}_{j,i\overline{\hat l}}$.

(a) By the K\"ahler symmetries of the curvature in an orthogonal frame of constant length, $\Theta^b_{j,i\bar a}=\Theta^a_{j,i\bar b}$. Hence $\mathsf T_{ijkl}=\epsilon_{\hat l}\epsilon_k\Theta^{\hat l}_{j,i\overline{\hat k}}$, and since $\epsilon_{\hat l}\epsilon_k=-\epsilon_l\epsilon_k=\epsilon_{\hat k}\epsilon_l$, we get $\mathsf T_{ijkl}=\mathsf T_{ijlk}$. With Lemma~\ref{lem:kapranov}(a), $\mathsf T$ is symmetric.

(b) Since $R_\nabla(u,\bar w)^*=R_\nabla(w,\bar u)$ for $u,w\in T^{1,0}X$, we have $\overline{\Theta^b_{j,i\bar a}}=-\Theta^j_{b,a\bar i}$ in an orthogonal frame of constant length. The formula for $\mathsf T$ gives $\Theta^j_{\hat k,\hat l\bar i}=\epsilon_i\epsilon_{\hat j}\mathsf T_{\hat l\hat k\hat j\hat i}$. Hence $\overline{\mathsf T_{ijkl}}=-\epsilon_{\hat l}\epsilon_k\epsilon_i\epsilon_{\hat j}\mathsf T_{\hat i\hat j\hat k\hat l}=-\epsilon_i\epsilon_j\epsilon_k\epsilon_l\mathsf T_{\hat i\hat j\hat k\hat l}$ by (a).

(c) Since $i^*\bar e^3=i^*\bar e^4=0$, $i^*\Phi_c=\mathsf T_{c2}\bar e^1-\mathsf T_{c1}\bar e^2$, so $i^*\Phi_c\wedge i^*\Phi_{\hat c}=(\mathsf T_{c1}\mathsf T_{\hat c2}-\mathsf T_{c2}\mathsf T_{\hat c1})\bar e^1\wedge\bar e^2$. By (b), $\mathsf T_{\hat c1}=\epsilon_c\overline{\mathsf T_{c2}}$ and $\mathsf T_{\hat c2}=-\epsilon_c\overline{\mathsf T_{c1}}$. Since $\bar\sigma_S=\bar e^1\wedge\bar e^2$ at $s_0$, (c) follows.
\end{proof}

\begin{definition}\label{def:patterns}
Let $i\colon S\to X$ be a trianalytic immersion. For $\mathfrak p=(\mathfrak p_1,\mathfrak p_2,\mathfrak p_3)\in\{\mathrm T,\mathrm N\}^3$ let $\mathcal C_{\mathfrak p}$ be the set of $c\in\{1,2,3,4\}^3$ with $c_r\in\{1,2\}$ if $\mathfrak p_r=\mathrm T$ and $c_r\in\{3,4\}$ if $\mathfrak p_r=\mathrm N$, and put
\[
 \cB_{\mathfrak p}:=-\frac12\int_S\sigma_S\wedge\sum_{c\in\mathcal C_{\mathfrak p}}\epsilon_c\,i^*\Phi_c\wedge i^*\Phi_{\hat c},
\]
computed in adapted frames. The integrand is the contraction of $i^*\Phi\wedge i^*\Phi$ with $\Pi_{\mathfrak p_1}\otimes\Pi_{\mathfrak p_2}\otimes\Pi_{\mathfrak p_3}$, where $\Pi_{\mathrm T}$ and $\Pi_{\mathrm N}$ are the components of $i^*\Pi$ in $\Lambda^2T_S$ and $\Lambda^2N$; hence it does not depend on the adapted frame. Since $\Pi^{jl}=0$ unless $l=\hat j$, we have $\sum_{\mathfrak p}\cB_{\mathfrak p}=\cB(i^*\Phi,i^*\Phi)$. Put $b_N:=\cB_{\mathrm{NNN}}$.
\end{definition}

\begin{lemma}\label{lem:positivity}
Let $i\colon S\to X$ be a trianalytic immersion and $\mathcal C\subset\{1,2,3,4\}^3$ with $\hat{\mathcal C}=\mathcal C$. Then at every point of $S$ and in every adapted frame,
\[
 -\frac12\,\sigma_S\wedge\sum_{c\in\mathcal C}\epsilon_c\,i^*\Phi_c\wedge i^*\Phi_{\hat c}=2\sum_{c\in\mathcal C}\bigl(|\mathsf T_{c1}|^2+|\mathsf T_{c2}|^2\bigr)dV_S .
\]
In particular, $\cB_{\mathfrak p}\ge0$ for every $\mathfrak p\in\{\mathrm T,\mathrm N\}^3$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:Tsym}(c), the left hand side equals $\frac12\sum_{c\in\mathcal C}(|\mathsf T_{c1}|^2+|\mathsf T_{c2}|^2)\,\sigma_S\wedge\bar\sigma_S$. By Lemma~\ref{lem:invariants}(a), we have $\sigma_S\wedge\bar\sigma_S=4\,dV_S$.
\end{proof}

\begin{lemma}\label{lem:twoT}
Let $i\colon S\to X$ be a trianalytic immersion. If $c\in\{1,2,3,4\}^3$ has exactly two entries in $\{1,2\}$, then $i^*\Phi_c=0$. In particular, $\cB_{\mathfrak p}=0$ if $\mathfrak p$ has exactly two entries $\mathrm T$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:kapranov}(a), we may assume $c_1,c_2\in\{1,2\}$ and $c_3\in\{3,4\}$. For $\bar e_a$ with $a\in\{1,2\}$, $\Theta(e_{c_1},\bar e_a)e_{c_2}\in T_S$, since $T_S$ is $\nabla$-parallel along $S$ (Lemma~\ref{lem:immersion}(b)). Since $\sigma(N,T_S)=0$, $i^*\Phi_c=\sum_{a=1,2}\sigma(e_{c_3},\Theta(e_{c_1},\bar e_a)e_{c_2})\,\bar e^a=0$.
\end{proof}

\begin{lemma}\label{lem:patternvalues}
Let $i\colon S\to X$ be a trianalytic immersion. Then $\cB_{\mathrm{TTT}}=e(S)$ and $\cB_{\mathrm{TNN}}=\cB_{\mathrm{NTN}}=\cB_{\mathrm{NNT}}=k$.
\end{lemma}
\begin{proof}
Let $R_S$ be the curvature of the Chern connection of $(T_S,i^*g)$, which is the restriction of $\nabla$ by Lemma~\ref{lem:immersion}(b), and put $\Theta_S:=(2\pi\sqrt{-1})^{-1}R_S$. For $c\in\{1,2\}^3$, $i^*\Phi_c=\sum_{a=1,2}\sigma(e_{c_3},\Theta_S(e_{c_1},\bar e_a)e_{c_2})\bar e^a$, i.e.\ $i^*\Phi_c$ is obtained from $\Theta_S$ by the construction of $\Phi$ from $\Theta$. Since $\sigma_S$ is parallel, $\tr\Theta_S=0$, and $c_2(\Theta_S):=-\frac12\tr(\Theta_S\wedge\Theta_S)$ represents $c_2(T_S)$. The computation in the proof of Lemma~\ref{lem:B3Ma}, applied to $(S,T_S,\sigma_S)$, gives $-\frac12\sigma_S\wedge\sum_{c\in\mathcal C_{\mathrm{TTT}}}\epsilon_c\,i^*\Phi_c\wedge i^*\Phi_{\hat c}=\sigma_S\wedge\iota_{\Pi_{\mathrm T}}c_2(\Theta_S)=c_2(\Theta_S)$, where the last equality holds since $\sigma_S\wedge\iota_{\Pi_{\mathrm T}}\beta=\beta$ for every $(2,2)$-form $\beta$ on $S$, as $\sigma_S=e^1\wedge e^2$ and $\Pi_{\mathrm T}=e_1\wedge e_2$ at $s_0$ in an adapted frame. Hence $\cB_{\mathrm{TTT}}=\int_Sc_2(T_S)=e(S)$. For $c\in\mathcal C_{\mathrm{TNN}}$, $i^*\Phi_c=\sum_{a=1,2}\sigma(e_{c_3},\Theta_N(e_{c_1},\bar e_a)e_{c_2})\bar e^a$, where $\Theta_N:=(2\pi\sqrt{-1})^{-1}R_N$. Since $\sigma|_N$ is $\nabla^N$-parallel, $\tr\Theta_N=0$, and $c_2(\Theta_N):=-\frac12\tr(\Theta_N\wedge\Theta_N)$ represents $c_2(N)$; the same computation applied to $(N,\nabla^N,\sigma|_N)$ gives $\cB_{\mathrm{TNN}}=\int_Sc_2(\Theta_N)=k$. Since $\Phi$ is symmetric and $\epsilon_c$, $\hat c$ are compatible with permutations of $c$, $\cB_{\mathrm{TNN}}=\cB_{\mathrm{NTN}}=\cB_{\mathrm{NNT}}$.
\end{proof}

\begin{proposition}\label{prop:curv}
Let $i\colon S\to X$ be a trianalytic immersion. Then the following hold.
\begin{enumerate}
\item $k\ge0$, and $k=0$ if and only if $\nabla^N$ is flat.
\item $b_N\ge0$ and $e(S)+3k+b_N=3Ma$. In particular,
\begin{equation}\label{eq:curv3}
 e(S)+3k\le3Ma .
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By Lemmas~\ref{lem:patternvalues} and~\ref{lem:positivity}, $k=2\int_S\sum_{c\in\mathcal C_{\mathrm{TNN}}}(|\mathsf T_{c1}|^2+|\mathsf T_{c2}|^2)dV_S\ge0$. The numbers $\mathsf T_{cl}$ with $c\in\mathcal C_{\mathrm{TNN}}$ and $l\in\{1,2\}$ are, up to signs, the coefficients $\sigma(e_{c_3},\Theta_N(e_{c_1},\bar e_{\hat l})e_{c_2})$ of the curvature of $\nabla^N$ in adapted frames. Hence $k=0$ if and only if $R_N=0$.

(b) Lemma~\ref{lem:positivity} gives $b_N\ge0$. Lemmas~\ref{lem:B3Ma}, \ref{lem:twoT} and~\ref{lem:patternvalues} give $3Ma=\sum_{\mathfrak p}\cB_{\mathfrak p}=e(S)+3k+b_N$.
\end{proof}

\begin{proposition}\label{prop:split}
Let $i\colon S\to X$ be a trianalytic immersion. Assume that $N=L\oplus L'$ is an orthogonal decomposition into $\nabla^N$-parallel $I$-holomorphic line subbundles. Then
\begin{equation}\label{eq:curv5}
 e(S)+5k\le3Ma .
\end{equation}
\end{proposition}
\begin{proof}
Since $J$ maps $L$ to $N\cap L^\perp=L'$, there are adapted frames with $e_3\in L\otimes\CC$ and $e_4\in L'\otimes\CC$, obtained from $v_3\in L$; we write $+:=3$ and $-:=4$. Since $\nabla^N$ preserves $L$ and $L'$ and $\sigma(L,L)=\sigma(L',L')=0$, for $u\in\{1,2\}$ we have $i^*\Phi_{u++}=i^*\Phi_{u--}=0$; put $\Phi^\pm_u:=i^*\Phi_{u+-}=i^*\Phi_{u-+}$. For $0\le r\le3$ let $\Phi^{(r)}:=i^*\Phi_c$ for $c\in\{+,-\}^3$ with $r$ entries $-$; by Lemma~\ref{lem:kapranov}(a), this does not depend on the order. Put $\cI(\beta):=-\frac12\int_S\sigma_S\wedge\beta$ for $(0,2)$-forms $\beta$, and
\[
 \cI_0:=\cI(\Phi^{(0)}\wedge\Phi^{(3)}),\qquad
 \cI_1:=\cI(\Phi^{(1)}\wedge\Phi^{(2)}),\qquad
 \cI_2:=\cI\Bigl(\sum_{u,v\in\{1,2\}}\Pi^{uv}\Phi^\pm_u\wedge\Phi^\pm_v\Bigr).
\]
A change of $v_3\in L$ multiplies $e_+$ by some $\lambda\in\CC$ with $|\lambda|=1$ and $e_-$ by $\lambda^{-1}$, and a change of $v_1$ changes $(e_1,e_2)$ by an element of $\SU(2)$; hence the integrands are independent of the adapted frame.

For $c\in\mathcal C_{\mathrm{TNN}}$, $i^*\Phi_c\ne0$ only if $\{c_2,c_3\}=\{+,-\}$, and then $\epsilon_c=-\epsilon_{c_1}$. Hence $\sum_{c\in\mathcal C_{\mathrm{TNN}}}\epsilon_c\,i^*\Phi_c\wedge i^*\Phi_{\hat c}=-2\sum_{u,v}\Pi^{uv}\Phi^\pm_u\wedge\Phi^\pm_v$, and Lemma~\ref{lem:patternvalues} gives $k=-2\cI_2$. Put $\mathcal C_0:=\{(+,+,+),(-,-,-)\}$ and $\mathcal C_1:=\mathcal C_{\mathrm{NNN}}\setminus\mathcal C_0$. Then $\hat{\mathcal C}_0=\mathcal C_0$, $\hat{\mathcal C}_1=\mathcal C_1$, and
\[
 \sum_{c\in\mathcal C_0}\epsilon_c\,i^*\Phi_c\wedge i^*\Phi_{\hat c}=2\Phi^{(0)}\wedge\Phi^{(3)},\qquad
 \sum_{c\in\mathcal C_1}\epsilon_c\,i^*\Phi_c\wedge i^*\Phi_{\hat c}=-6\Phi^{(1)}\wedge\Phi^{(2)}.
\]
Hence $b_N=2\cI_0-6\cI_1$, and Lemma~\ref{lem:positivity} gives $\cI_0\ge0$ and $\cI_1\le0$.

Put $\mathcal J(ij|kl):=\sum_{m,n}\Pi^{mn}i^*\Phi_{ijm}\wedge i^*\Phi_{kln}$. It is symmetric under $i\leftrightarrow j$, $k\leftrightarrow l$ and $(ij)\leftrightarrow(kl)$. Using $\Pi^{+-}=1$, $\Pi^{-+}=-1$ and $i^*\Phi_{++u}=i^*\Phi_{--u}=0$ for $u\in\{1,2\}$, we get
\begin{gather*}
 \mathcal J(++|--)=\Phi^{(0)}\wedge\Phi^{(3)}-\Phi^{(1)}\wedge\Phi^{(2)},\\
 \mathcal J(+-|+-)=\mathcal J(+-|-+)=2\Phi^{(1)}\wedge\Phi^{(2)}+\sum_{u,v}\Pi^{uv}\Phi^\pm_u\wedge\Phi^\pm_v .
\end{gather*}
The value at $(e_+,e_+,e_-,e_-)$ of the symmetrization in Lemma~\ref{lem:kapranov}(c) is $\frac13(\mathcal J(++|--)+\mathcal J(+-|+-)+\mathcal J(+-|-+))$. It is the image of a $\bar\partial$-exact form under the holomorphic projection $\Sym^4(i^*\Omega^1_X)\to(L^\vee)^{\otimes2}\otimes(L'^\vee)^{\otimes2}\cong\cO_S$, where the isomorphism is induced by $\sigma\colon L\otimes L'\cong\cO_S$; hence it is $\bar\partial$-exact on $S$, and $\cI$ vanishes on it by Stokes' theorem. Therefore $\cI_0+3\cI_1+2\cI_2=0$.
Hence $b_N=2\cI_0-6\cI_1=-12\cI_1-4\cI_2=2k-12\cI_1\ge2k$, and Proposition~\ref{prop:curv}(b) gives $3Ma=e(S)+3k+b_N\ge e(S)+5k$.
\end{proof}
\noindent For the IHX relation used in the proof, see \cite[(5.2.4)]{Kap99}.

\begin{corollary}\label{cor:split-cover}
Let $i\colon S\to X$ be a trianalytic immersion in case \textup{(N2)} of Lemma~\ref{lem:holonomy}. Then \eqref{eq:curv5} holds.
\end{corollary}
\begin{proof}
Let $j\colon S'\to S$ be as in Lemma~\ref{lem:holonomy}. Then $i\circ j$ is a trianalytic immersion with normal bundle $j^*N=L_\xi\oplus L'_\xi$, and its invariants are $\deg j\cdot a$, $\deg j\cdot e(S)$ and $\deg j\cdot k$. Proposition~\ref{prop:split} for $i\circ j$ gives \eqref{eq:curv5}.
\end{proof}

\section{A double point formula}\label{sec:double}
In this section, we prove the double point formula for the normalization of a trianalytic surface (Proposition~\ref{prop:double}). Throughout this section, $X$ is a compact hyper-K\"ahler fourfold, and we use Notation~\ref{not:structure} with $\xi=\xi_0$; thus $(X,I)$ is projective. For a trianalytic surface $T\subset X$ with normalization $i\colon S\to X$, $S$ is finite over the projective variety $T$, hence $S$ is projective and, by GAGA, $i$ is a finite unramified morphism of smooth projective varieties.

\begin{proposition}\label{prop:double}
Let $i\colon S\to X$ be the normalization of a trianalytic surface. Then
\begin{equation}\label{eq:double}
 36a^2-3Ma+e(S)-k=12\sum_{(x,y)\in D_2(S)}\sin^{-2}\vartheta_{xy}.
\end{equation}
\end{proposition}

\subsection{Conventions}
\begin{notation}\label{not:hodge}
Let $Y$ be a smooth projective variety of dimension $n$ and $D(Y):=D^b_{\mathrm{coh}}(Y)$. We identify $H^q(Y,\Omega^p_Y)$ with the Dolbeault cohomology $H^{p,q}(Y)$, and put $\lambda:=2\pi\sqrt{-1}$. For $G\in D(Y)$ let $\At(G)\in\Ext^1(G,G\otimes\Omega^1_Y)$ be its Atiyah class, $\At_j(G)\in\Ext^j(G,G\otimes\Omega^j_Y)$ the image of $\frac1{j!}\At(G)^j$, and $\ch^H_j(G):=\tr_G(\At_j(G))\in H^j(Y,\Omega^j_Y)$, where $\tr_G$ is the trace. For $\gamma\in H^r(Y,\Lambda^jT_Y)$, let $\gamma_G:=\iota_\gamma\At_j(G)\in\Ext^{j+r}(G,G)$ be the composite of $\At_j(G)$ with the map $G\otimes\Omega^j_Y\to G[r]$ induced by $\gamma$. The Serre trace is $\Tr_Y\colon H^n(Y,\omega_Y)\to\CC$, $\Tr_Y([\beta]):=\lambda^{-n}\int_Y\beta$. We use the following standard facts.
\begin{enumerate}
\item[(H1)] For $G\in D(Y)$ and even $j$, $\ch^H_j(G)=\lambda^j\ch_j(G)$. Indeed, $\At$ of a Hermitian vector bundle is represented by the curvature of its Chern connection \cite[(1.3.2)]{Kap99}, and $\ch$ is additive.
\item[(H2)] For $G,G'\in D(Y)$, a coherent sheaf $\mathcal W$ on $Y$, $\varphi_1\in\Ext^r(G,G')$ and $\varphi_2\in\Ext^{r'}(G',G\otimes\mathcal W)$, one has $\tr_G(\varphi_2\circ\varphi_1)=(-1)^{rr'}\tr_{G'}((\varphi_1\otimes\id_{\mathcal W})\circ\varphi_2)$ in $H^{r+r'}(Y,\mathcal W)$.
\item[(H3)] For $\gamma$ as above, $\gamma_G$ is the action on $G$ of the image of $\gamma$ under the Hochschild--Kostant--Rosenberg map in $\Ext^*_{Y\times Y}(\cO_\Delta,\cO_\Delta)$ \cite[Proposition~4.4]{Cal05}; hence $\gamma_{G'}\circ\varphi=\varphi[j+r]\circ\gamma_G$ for $\varphi\in\Hom(G,G')$. Moreover $\gamma_{\cO_Y}=0$ for $j\ge1$, and $\tr_G(\gamma_G)=\iota_\gamma\ch^H_j(G)$.
\item[(H4)] Let $\cT\in\bigoplus_pH^p(Y,\Omega^p_Y)$ be the square root of the Todd class in Hodge cohomology with component $1$ in $H^0(Y,\cO_Y)$, let $\cT_p\in H^p(Y,\Omega^p_Y)$ be its component of degree $p$, and for $\beta\in H^p(Y,\Omega^p_Y)$ and a polyvector class $\gamma$ let $\beta\lrcorner\gamma$ be the contraction, $\langle\eta,\beta\lrcorner\gamma\rangle=\langle\beta\wedge\eta,\gamma\rangle$. Then the map $\gamma\mapsto(\cT\lrcorner\gamma)_G$ is multiplicative on polyvector classes of even degree \cite[Corollary~1.5]{CVdB10}. In \cite{CVdB10} the map on $j$-vectors and the contraction by $j$-forms differ from ours by the sign $(-1)^{j(j-1)/2}$; for even $j$ these signs are multiplicative, so the statement holds in our conventions.
\item[(H5)] If $n=4$, $o\in Y$ and $z_1,\dots,z_4$ is a regular system of parameters of $\cO_{Y,o}$, let $\varepsilon_z\in\Ext^4_Y(\CC_o,\cO_Y)$ correspond to $\partial_{z_1}\wedge\dots\wedge\partial_{z_4}\in\det T_oY$ under the fundamental local isomorphism $\Ext^4_Y(\CC_o,\cO_Y)\cong\det T_oY$ \cite[Tag~0BR0]{Sta}, and let $\mathrm{ev}_o\colon\cO_Y\to\CC_o$ be the evaluation. Then $\Tr_Y(\Omega'\cup(\varepsilon_z\circ\mathrm{ev}_o))=\Omega'_o(\partial_{z_1},\dots,\partial_{z_4})$ for every $\Omega'\in H^0(Y,\omega_Y)$; this is the normalization of the trace by the Grothendieck residue \cite[Chapter~5, \S1]{GH78}.
\end{enumerate}
\end{notation}

\subsection{The object \texorpdfstring{$F$}{F}}
\begin{notation}\label{not:F}
Let $i\colon S\to X$ be the normalization of a trianalytic surface, $F:=i_*\cO_S\in D(X)$, $p\colon\cO_X\to F$ the restriction of functions and $m_F\colon F\otimes^{\mathbf L}F\to F$ the multiplication. For $o\in X$ let $\hat\cO_o$ be the completion of $\cO_{X,o}$. For $x\in i^{-1}(o)$ let $F_x:=\hat\cO_{S,x}$, a quotient of $\hat\cO_o$ defining a smooth surface germ $B_x$; then $F\otimes\hat\cO_o=\bigoplus_{x\in i^{-1}(o)}F_x$. Let $\Pi_N\in H^0(S,\Lambda^2N)$ be the component of $i^*\Pi$ in $\Lambda^2N$; it vanishes nowhere by Lemma~\ref{lem:immersion}(a). For $x\in S$, $N_x$ denotes the fibre of $N$ at $x$.
\end{notation}

\begin{lemma}\label{lem:dualF}
The following hold.
\begin{enumerate}
\item $\RHom(F,\cO_X)\cong i_*(\det N)[-2]$; hence $\Hom_{D(X)}(F,\cO_X[2])\cong H^0(S,\det N)$.
\item For $q\in\Hom(F,\cO_X[2])$ corresponding to $\pm\Pi_N$, the pairing $q\circ m_F\colon F\otimes^{\mathbf L}F\to\cO_X[2]$ is symmetric and induces an isomorphism $\psi_F\colon F\to F^\vee[2]$, where $F^\vee:=\RHom(F,\cO_X)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Grothendieck duality for the finite morphism $i$ \cite[III, Theorem~6.7]{Har66}, $\RHom(i_*\cO_S,\cO_X)\cong i_*i^!\cO_X$. Since $S$ and $X$ are smooth and $i$ is unramified, $i^!\cO_X\cong\omega_S\otimes i^*\omega_X^{-1}[-2]$ (for closed immersions, see \cite[Tag~0BR0]{Sta}), and $0\to T_S\to i^*T_X\to N\to0$ gives $\omega_S\otimes i^*\omega_X^{-1}\cong\det N$.

(b) Since $m_F$ is commutative, $q\circ m_F$ is symmetric. The adjoint $F\to\RHom(F,\cO_X[2])\cong i_*\det N$ of $q\circ m_F$ is $\cO_S$-linear and maps $1$ to $\pm\Pi_N$; since $\Pi_N$ vanishes nowhere, it is an isomorphism.
\end{proof}

\begin{definition}\label{def:wv}
Put $\fv:=\Pi_F\in\Ext^2(F,F)$ (Notation~\ref{not:hodge}), and $\fw:=p[2]\circ q\in\Ext^2(F,F)$ for $q$ as in Lemma~\ref{lem:dualF}(b). Lemmas~\ref{lem:vw}--\ref{lem:involution} hold for both signs of $q$, and the sign of $q$ is fixed in Lemma~\ref{lem:symbols}.
\end{definition}

\begin{lemma}\label{lem:vw}
One has $\fv\circ p=0$ and $\fv[2]\circ\fw=0$.
\end{lemma}
\begin{proof}
By (H3), $\fv\circ p=p[2]\circ\Pi_{\cO_X}=0$. Hence $\fv[2]\circ\fw=(\fv\circ p)[2]\circ q=0$.
\end{proof}

\subsection{The local structure of \texorpdfstring{$\RHom(F,F)$}{RHom(F,F)}}
\begin{lemma}\label{lem:decomp}
Let $\cR:=\RHom(F,F)\in D(X)$. Then there is a decomposition
\[
 \cR\cong\cR_\Delta\oplus\bigoplus_{(x,y)\in D_2(S)}\cR_{xy}
\]
with the following properties.
\begin{enumerate}
\item $\cR_{xy}$ is supported at $o:=i(x)$, and $\cR_{xy}\otimes\hat\cO_o\cong\RHom_{\hat\cO_o}(F_y,F_x)\cong\CC_o\otimes\det N_y[-2]$.
\item $\mathcal H^j(\cR_\Delta)\cong i_*\Lambda^jN$ for $0\le j\le2$, and $\mathcal H^j(\cR_\Delta)=0$ otherwise.
\item The multiplication $i_*\cO_S\to\cHom(F,F)=\mathcal H^0(\cR)$ is an isomorphism, and $\tau_{\le0}\cR=\tau_{\le0}\cR_\Delta\cong i_*\cO_S$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $F$ is perfect, $\cR\cong F^\vee\otimes^{\mathbf L}F$, and Lemma~\ref{lem:dualF} gives $\cR\cong(F\otimes^{\mathbf L}F)[-2]$. By the projection formula, $F\otimes^{\mathbf L}F\cong\mathbf R(i\circ\pr_1)_*\mathbf L(i\times i)^*\cO_{\Delta_X}$, where $\pr_1\colon S\times S\to S$. The cohomology sheaves of $\mathbf L(i\times i)^*\cO_{\Delta_X}$ are coherent and supported on $(i\times i)^{-1}(\Delta_X)=\Delta_S\sqcup D_2(S)$, a disjoint union of closed subsets by Lemma~\ref{lem:doublepoints}(b); hence this complex is the direct sum of complexes supported on $\Delta_S$ and on the points of $D_2(S)$. This gives the decomposition.

(a) At $(x,y)\in D_2(S)$, the germs $B_x,B_y$ are smooth and transverse by Lemma~\ref{lem:doublepoints}(a), so $F_x\otimes^{\mathbf L}_{\hat\cO_o}F_y\cong\CC_o$; with $F_y^\vee\cong F_y\otimes\det N_y[-2]$ from Lemma~\ref{lem:dualF}(a), we get $\RHom(F_y,F_x)\cong F_y^\vee\otimes^{\mathbf L}F_x\cong\CC_o\otimes\det N_y[-2]$.

(b) Near $x\in S$, $i$ is a closed embedding whose ideal is generated by a regular sequence $(y_1,y_2)$, and the Koszul resolution gives $\mathcal Tor_l(\cO_{B_x},\cO_{B_x})\cong\Lambda^lN^\vee|_{B_x}$. Hence $\mathcal H^j(\cR_\Delta)\cong\Lambda^{2-j}N^\vee\otimes\det N\cong\Lambda^jN$.

(c) For $x\ne y$, $\Hom(F_y,F_x)=0$, since $F_x$ is a domain and the ideal of $B_y$ has nonzero image in $F_x$. Hence $\cHom(F,F)=i_*\cHom_{\cO_S}(\cO_S,\cO_S)=i_*\cO_S$, and $\mathcal H^j(\cR)=0$ for $j<0$; by (a), $\mathcal H^0(\cR)=\mathcal H^0(\cR_\Delta)$.
\end{proof}

\begin{lemma}\label{lem:involution}
For $\varphi\in\Ext^{2r}(F,F)$ put $\varphi^\dagger:=\psi_F^{-1}[2r]\circ\varphi^\vee[2]\circ\psi_F$, where $\varphi^\vee\in\Ext^{2r}(F^\vee,F^\vee)$ is the dual. Then the following hold.
\begin{enumerate}
\item $(\varphi_1\varphi_2)^\dagger=\varphi_2^\dagger\varphi_1^\dagger$ and $\varphi^{\dagger\dagger}=\varphi$, and $(\alpha\cdot\id_F)^\dagger=\alpha\cdot\id_F$ for $\alpha\in H^{2r}(X,\cO_X)$.
\item The map $\dagger$ is induced by an involution $\iota_\cR$ of $\cR$ in $D(X)$ which preserves $\cR_\Delta$, maps $\cR_{xy}$ to $\cR_{yx}$, and acts on $\mathcal H^j(\cR_\Delta)$ by $(-1)^j$.
\item $\fw^\dagger=\fw$ and $\fv^\dagger=\fv$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Duality reverses composition, and $\psi_F^\vee[2]=\psi_F$ since $q\circ m_F$ is symmetric. Scalar classes are $\cO_X$-linear and commute with $\psi_F$.

(b) The involution $\iota_\cR$ is conjugation by $\psi_F$ composed with dualization on $\cR=\RHom(F,F)$. Under $\cR\cong(F\otimes^{\mathbf L}F)[-2]$, it corresponds to the symmetry $\mathrm{sw}$ of $F\otimes^{\mathbf L}F$ with the Koszul sign rule, since $q\circ m_F$ is symmetric. Hence $\iota_\cR$ preserves the summand over $\Delta_S$ and exchanges the summands over $(x,y)$ and $(y,x)$. With the Koszul resolution $K$ of $\cO_{B_x}$ on $(y_1,y_2)$ with generators $e_1,e_2$, $\mathcal Tor_1$ is generated by the classes of the cycles $e_l\otimes1-1\otimes e_l$, which satisfy $\mathrm{sw}(e_l\otimes1-1\otimes e_l)=-(e_l\otimes1-1\otimes e_l)$. Since $\mathcal Tor_\bullet$ is the exterior algebra on $\mathcal Tor_1$, $\mathrm{sw}$ acts on $\mathcal Tor_l$ by $(-1)^l$, hence $\iota_\cR$ acts on $\mathcal H^j(\cR_\Delta)\cong\mathcal Tor_{2-j}\otimes\det N$ by $(-1)^j$.

(c) By the definition of $\psi_F$, a class $\varphi\in\Ext^{2r}(F,F)$ satisfies $\varphi^\dagger=\varphi$ if and only if $(q\circ m_F)\circ(\varphi\otimes\id_F)=(q\circ m_F)\circ(\id_F\otimes\varphi)$. By the unit identities $m_F\circ(p\otimes\id_F)=\id_F=m_F\circ(\id_F\otimes p)$, both sides are equal to $q\otimes q\colon F\otimes^{\mathbf L}F\to\cO_X[4]$ for $\varphi=\fw$; hence $\fw^\dagger=\fw$. By the Leibniz rule for Atiyah classes and $\At(\cO_X)=0$, applied to the evaluation $F^\vee\otimes F\to\cO_X$, we have $\At(F^\vee)=-\At(F)^\vee$, where $(-)^\vee$ is the graded transpose. For $\At(F)=\sum_ie^i\otimes A_i$, the graded transpose gives $(\sum_{i,j}\Pi^{ij}A_iA_j)^\vee=-\sum_{i,j}\Pi^{ij}A_j^\vee A_i^\vee=\sum_{i,j}\Pi^{ij}A_i^\vee A_j^\vee$, by the antisymmetry of $\Pi^{ij}$. Hence $\fv^\vee=\Pi_{F^\vee}$, and (H3) for $\psi_F$ gives $\fv^\dagger=\psi_F^{-1}[2]\circ\Pi_{F^\vee[2]}\circ\psi_F=\Pi_F=\fv$.
\end{proof}

\begin{lemma}\label{lem:symbols}
Let $\mathrm{smb}\colon H^2(X,\cR_\Delta)\to H^0(X,\mathcal H^2(\cR_\Delta))=H^0(S,\det N)$ be the edge map. Then the components $\fv_\Delta$ and $\fw_\Delta$ of $\fv$ and $\fw$ in $H^2(X,\cR_\Delta)$ satisfy $\mathrm{smb}(\fv_\Delta)\in\{\Pi_N,-\Pi_N\}$ and $\mathrm{smb}(\fw_\Delta)\in\{\Pi_N,-\Pi_N\}$, and $\mathrm{smb}(\fw_\Delta)$ changes sign with $q$. From now on we fix the sign of $q$ with $\mathrm{smb}(\fw_\Delta)=\mathrm{smb}(\fv_\Delta)$.
\end{lemma}
\begin{proof}
Near $x\in S$ choose coordinates $(x_1,x_2,y_1,y_2)$ with $B_x=\{y_1=y_2=0\}$ and the Koszul resolution $K\colon0\to\cO e_{12}\to\cO e_1\oplus\cO e_2\to\cO$ with $e_l\mapsto y_l$ and $e_{12}\mapsto y_1e_2-y_2e_1$. The trivial connection on the terms of $K$ represents $\At(\cO_{B_x})$ by $[d,\delta]$, which maps $e_l\mapsto dy_l$ and $e_{12}\mapsto dy_1\otimes e_2-dy_2\otimes e_1$, i.e.\ $\pm\sum_ldy_l\otimes\iota_l$, with $\iota_l$ the contraction with the dual of $e_l$. Hence $\At_2(\cO_{B_x})$ is represented by $\pm dy_1\wedge dy_2\otimes\varepsilon_{\mathrm{top}}$, where $\varepsilon_{\mathrm{top}}\colon e_{12}\mapsto1$, and $\iota_\Pi$ gives $\pm\Pi(dy_1,dy_2)\varepsilon_{\mathrm{top}}$. The class of $\varepsilon_{\mathrm{top}}$ corresponds to $\partial_{y_1}\wedge\partial_{y_2}\in\det N$, and $\Pi(dy_1,dy_2)\partial_{y_1}\wedge\partial_{y_2}=\Pi_N$. Since $\mathrm{smb}$ is computed locally on $S$, and near $x$ the summand $\cR_\Delta$ is $\RHom(F_x,F_x)$ for the branch through $x$ (Lemma~\ref{lem:decomp}), this computes $\mathrm{smb}$ of the component of $\fv$ in $\cR_\Delta$. The component of $p[2]\circ q$ in $\cR_\Delta$ has symbol corresponding to the class of $q$, which is $\pm\Pi_N$.
\end{proof}

\begin{lemma}\label{lem:zn}
Write $\fw=\fw_\Delta+\fn$ with $\fw_\Delta\in H^2(X,\cR_\Delta)$ as in Lemma~\ref{lem:symbols} and $\fn=\sum_{(x,y)\in D_2(S)}\fn_{xy}$ with $\fn_{xy}\in H^2(X,\cR_{xy})$. Then the following hold.
\begin{enumerate}
\item $\fv\in H^2(X,\cR_\Delta)$.
\item There is $\alpha\in H^2(X,\cO_X)$ with $\fz:=\fw_\Delta-\fv=\alpha\cdot\id_F$.
\item $\tr_F(\fz)=\tr_F(\fn)=0$ and $(\fw-\fv)^2=\fn^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The decomposition of Lemma~\ref{lem:decomp} is induced, near each $o\in i(D_2(S))$, by the decomposition $F\otimes\hat\cO_o=\bigoplus_xF_x$. By (H3), $\Pi$ acts compatibly with the inclusions $F_x\to F\otimes\hat\cO_o$, so $\fv$ has no component in $\cR_{xy}$.

(b) By Lemma~\ref{lem:involution}(b), $\iota_\cR$ preserves $\cR_\Delta$; since truncations are functorial, it acts on $\tau_{\le j}\cR_\Delta$ and $\tau_{\ge j}\cR_\Delta$ compatibly with the truncation triangles, and by $(-1)^j$ on $\mathcal H^j(\cR_\Delta)$. By Lemma~\ref{lem:involution}(c), $\fw$ and $\fv$ are self-adjoint, hence so are $\fw_\Delta$ and $\fz$, i.e.\ $\iota_\cR(\fz)=\fz$. Let $y$ be the image of $\fz$ in $H^2(X,\tau_{\ge1}\cR_\Delta)$. By Lemma~\ref{lem:decomp}(b), the triangle $i_*N[-1]\to\tau_{\ge1}\cR_\Delta\to i_*\det N[-2]$ gives the exact sequence
\[
 H^1(S,N)\xrightarrow{\ \varphi\ }H^2(X,\tau_{\ge1}\cR_\Delta)\to H^0(S,\det N),
\]
and the second map sends $y$ to $\mathrm{smb}(\fz)$, which is $0$ by Lemma~\ref{lem:symbols}. Hence $y=\varphi(y_1)$ for some $y_1\in H^1(S,N)$. Since $\iota_\cR$ acts on $H^1(S,N)$ by $-1$, $y=\iota_\cR(y)=\varphi(-y_1)=-y$, so $y=0$. By Lemma~\ref{lem:decomp}(c), the triangle $i_*\cO_S\cong\tau_{\le0}\cR_\Delta\to\cR_\Delta\to\tau_{\ge1}\cR_\Delta$ shows that $\fz$ is the image of some $\beta\in H^2(S,\cO_S)$. By Lemma~\ref{lem:immersion}(c), $H^2(S,\cO_S)=\CC\,i^*[\bar\sigma]$; write $\beta=i^*\alpha$ with $\alpha\in\CC[\bar\sigma]\subset H^2(X,\cO_X)$. Since the map $H^*(S,\cO_S)\to\Ext^*(F,F)$ is induced by multiplication, $\fz=\alpha\cdot\id_F$.

(c) Since $\rk F=0$, $\tr_F(\fz)=\alpha\cdot\rk F=0$. The trace of an endomorphism with only off-diagonal components with respect to $F\otimes\hat\cO_o=\bigoplus_xF_x$ vanishes, so $\tr_F(\fn)=0$. We have $\fz^2=\alpha^2\cdot\id_F$, which is the image of $i^*\alpha^2\in H^4(S,\cO_S)=0$; hence $\fz^2=0$. Since $\alpha\cdot(-)$ preserves the summands of $\cR$, $\fz\fn$ and $\fn\fz$ lie in $\bigoplus H^4(X,\cR_{xy})=\bigoplus H^2(X,\CC_{i(x)})=0$. Hence $(\fw-\fv)^2=(\fz+\fn)^2=\fn^2$.
\end{proof}

\subsection{Three traces}
For $\varphi\in\Ext^4(F,F)$ put $\Tr_\Omega(\varphi):=\Tr_X(\Omega\cup\tr_F(\varphi))$.

\begin{lemma}\label{lem:traces}
One has $\Tr_\Omega(\fw^2)+\Tr_\Omega(\fv^2)=\Tr_\Omega(\fn^2)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:zn}(c), $\Tr_\Omega(\fn^2)=\Tr_\Omega(\fw^2)-\Tr_\Omega(\fw\fv)-\Tr_\Omega(\fv\fw)+\Tr_\Omega(\fv^2)$. By (H2), $\Tr_\Omega(\fw\fv)=\Tr_\Omega(\fv\fw)$, and $\fv\fw=0$ by Lemma~\ref{lem:vw}.
\end{proof}

\begin{lemma}\label{lem:trw}
Let $[S]:=i_*1\in H^4(X,\QQ)$. Then $\iota_\Pi[S]=\frac{3a}2[\bar\sigma]$ in $H^{0,2}(X)$, and $\Tr_\Omega(\fw^2)=3a^2$.
\end{lemma}
\begin{proof}
Write $\iota_\Pi[S]=\mu_0[\bar\sigma]$. As in the proof of Lemma~\ref{lem:theta}, Lemma~\ref{lem:volforms} and Lemma~\ref{lem:invariants}(b) give $\frac43\mu_0=\int_X\Omega\wedge\bar\sigma\wedge\iota_\Pi[S]=\int_X\sigma\wedge\bar\sigma\wedge[S]=\int_S\sigma_S\wedge\bar\sigma_S=2a$, so $\mu_0=3a/2$.

By (H2), $\tr_F(\fw)=\tr_{\cO_X}(q\circ p)=q\circ p\in H^2(X,\cO_X)$. By Lemma~\ref{lem:zn}, $\tr_F(\fw)=\tr_F(\fv)$, and by (H3), (H1) and the Grothendieck--Riemann--Roch theorem $\ch_2(F)=[S]$ \cite[Theorem~15.2]{Ful98}, $\tr_F(\fv)=\iota_\Pi\ch^H_2(F)=\lambda^2\iota_\Pi[S]=\lambda^2\frac{3a}2[\bar\sigma]$. Since $\fw^2=p[4]\circ(q\circ p)[2]\circ q$, (H2) gives $\tr_F(\fw^2)=(q\circ p)^2=\lambda^4\frac{9a^2}4[\bar\sigma]^2$. Hence $\Tr_\Omega(\fw^2)=\frac{9a^2}4\int_X\Omega\wedge\bar\sigma^2=3a^2$.
\end{proof}

\begin{lemma}\label{lem:trv}
One has $\Tr_\Omega(\fv^2)=\frac{e(S)-k}{12}-\frac{Ma}4$.
\end{lemma}
\begin{proof}
Since $\det T_X\cong\cO_X$, we have $\ch^H_1(T_X)=\At(\det T_X)=0$. Since the logarithm of the square root of the Todd class is $\ch_1/4$ plus a power series in the $\ch_{2l}$, $l\ge1$, we get $\cT=1+\cT_2+\cT_4$, and (H1) and Lemma~\ref{lem:chern}(a) give $\cT_2=\lambda^2c_2/24$. Put $\theta:=\cT_2\lrcorner\Pi=\iota_\Pi\cT_2\in H^2(X,\cO_X)$. By Lemma~\ref{lem:theta}, $\theta=\lambda^2\frac{M}{16}[\bar\sigma]$. Since $\cT\lrcorner\Pi=\Pi+\theta$ and $\cT\lrcorner\theta=\theta$, we have $\Pi=\cT\lrcorner(\Pi-\theta)$. By (H4),
\[
 \fv^2=\bigl(\cT\lrcorner(\Pi-\theta)^2\bigr)_F=\bigl(\Pi^2+\cT_2\lrcorner\Pi^2-2\theta\Pi\bigr)_F+\beta\cdot\id_F,
\]
with $\beta:=\cT_4\lrcorner\Pi^2-\theta^2\in H^4(X,\cO_X)$. Since $\rk F=0$, $\tr_F(\beta\cdot\id_F)=0$. By (H3),
\[
 \tr_F(\fv^2)=\iota_{\Pi^2}\ch^H_4(F)+\iota_{\Pi^2}(\cT_2\wedge\ch^H_2(F))-2\theta\cup\iota_\Pi\ch^H_2(F).
\]
By the Grothendieck--Riemann--Roch theorem, $\ch(F)=i_*(\td(N)^{-1})=[S]-\frac k{12}[\mathrm{pt}]$, since $c_1(N)=0$ in $H^2(S,\QQ)$; with (H1), $\ch^H_2(F)=\lambda^2[S]$ and $\ch^H_4(F)=-\lambda^4\frac k{12}[\mathrm{pt}]$. For $\gamma\in H^4(X,\Omega^4_X)$, $\Omega\cup\iota_{\Pi^2}\gamma=2\gamma$. Hence $\Tr_X(\Omega\cup\iota_{\Pi^2}\ch^H_4(F))=-\frac k6$ and
\[
 \Tr_X\bigl(\Omega\cup\iota_{\Pi^2}(\cT_2\wedge\ch^H_2(F))\bigr)=\frac1{12}\int_Xc_2\wedge[S]=\frac1{12}\int_Sc_2(T_S\oplus N)=\frac{e(S)+k}{12}.
\]
By Lemma~\ref{lem:trw}, $\Tr_X(\Omega\cup\theta\cup\iota_\Pi\ch^H_2(F))=\frac M{16}\cdot\frac{3a}2\int_X\Omega\wedge\bar\sigma^2=\frac{Ma}8$. Summing up gives the assertion.
\end{proof}
\noindent For the action of polyvector fields through the Atiyah class and its Todd correction, see \cite[Proposition~4.4]{Cal05} and \cite[Corollary~1.5]{CVdB10}.

\begin{lemma}\label{lem:trn}
One has $\Tr_\Omega(\fn^2)=\sum_{(x,y)\in D_2(S)}\sin^{-2}\vartheta_{xy}$.
\end{lemma}
\begin{proof}
For $(x,y),(x',y')\in D_2(S)$, the composite $\fn_{xy}\circ\fn_{x'y'}$ maps the branch $F_{y'}$ to $F_x$ through $F_{x'}$ and $F_y$; it vanishes unless $x'=y$, and its trace vanishes unless moreover $y'=x$. Hence $\Tr_\Omega(\fn^2)=\sum_{(x,y)}\Tr_\Omega(\fn_{xy}\circ\fn_{yx})$.

Fix $(x,y)\in D_2(S)$, put $o:=i(x)$ and $\vartheta:=\vartheta_{xy}$. Choose unit vectors $v_x\in T_x$ and $v_\perp\in T_x^\perp$. As in the proof of Lemma~\ref{lem:holonomy}, $\HH^2\to T_oX$, $(q_1,q_2)\mapsto q_1v_x+q_2v_\perp$, is an isometry of left $\HH$-modules with $T_x=\HH\oplus0$, where $\HH$ acts on $T_oX$ through $I,J,K$. For unit quaternions $r_1,r_2$, the map $(q_1,q_2)\mapsto(q_1r_1,q_2r_2)$ preserves $g_o$, $I$, $J$, $K$, $\sigma_o$ and $T_x$. By Lemma~\ref{lem:doublepoints}(c), $T_y=\HH\cdot(\alpha,\beta)$ with $|\alpha|=\cos\vartheta$ and $|\beta|=\sin\vartheta>0$; applying this map with $r_2=\bar\beta/|\beta|$, and $r_1=\bar\alpha/|\alpha|$ if $\alpha\ne0$, we may assume $\alpha=\cos\vartheta$ and $\beta=\sin\vartheta$. Choosing $I$-complex coordinates on $\HH$ with $\sigma_\HH=dz_1\wedge dz_2$, we get linear coordinates $(x_1,x_2,y_1,y_2)$ on $T_oX$ with
\[
 \sigma_o=dx_1\wedge dx_2+dy_1\wedge dy_2,\qquad T_x=\{y_1=y_2=0\},\qquad T_y=\{u_1=u_2=0\},
\]
where $u_l:=-\sin\vartheta\,x_l+\cos\vartheta\,y_l$. Then $\Omega_o=dx_1\wedge dx_2\wedge dy_1\wedge dy_2$ and $\Pi_o(dy_1,dy_2)=\Pi_o(du_1,du_2)=\cos^2\vartheta+\sin^2\vartheta=1$. Choose generators $\tilde y_1,\tilde y_2$ of the ideal of $B_x$ and $\tilde u_1,\tilde u_2$ of the ideal of $B_y$ in $\hat\cO_o$ with $d\tilde y_l(o)=dy_l$ and $d\tilde u_l(o)=du_l$. Then $(\tilde u_1,\tilde u_2,\tilde y_1,\tilde y_2)$ is a regular system of parameters, and the tensor product of the Koszul resolutions $K(\tilde u)$ of $F_y$ and $K(\tilde y)$ of $F_x$ is the Koszul resolution $K(\tilde u,\tilde y)$ of $\CC_o$.

By construction, $\fn_{xy}=p_x\circ q_y$, where $q_y\colon F_y\to\hat\cO_o[2]$ is the Koszul top class of $K(\tilde u)$ multiplied by $\pm\Pi_o(du_1,du_2)=\pm1$ and $p_x\colon\hat\cO_o\to F_x$ is the restriction; similarly $\fn_{yx}=p_y\circ q_x$ with the same sign. By Lemma~\ref{lem:decomp}(a) and \cite[Tag~0BR0]{Sta}, the composition followed by the trace defines a pairing $\cR_{xy}\otimes^{\mathbf L}\cR_{yx}\to\cO_X$, i.e.\ a linear map $\det N_y\otimes\det N_x\to\Ext^4_X(\CC_o,\cO_X)\cong\det T_oX$, under which $\tr_F(\fn_{xy}\circ\fn_{yx})=\varepsilon_{(\tilde u,\tilde y)}\circ\mathrm{ev}_o$. Indeed, the product of the dual top generators of $K(\tilde u)$ and $K(\tilde y)$ is the dual top generator of $K(\tilde u,\tilde y)$, and the two signs $\pm1$ cancel. By (H5),
\[
 \Tr_\Omega(\fn_{xy}\circ\fn_{yx})=\frac{\Omega_o}{du_1\wedge du_2\wedge dy_1\wedge dy_2}=\det\frac{\partial(u_1,u_2,y_1,y_2)}{\partial(x_1,x_2,y_1,y_2)}^{-1}=\frac1{\sin^2\vartheta}.
\qedhere\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:double}]
By Lemmas~\ref{lem:traces}, \ref{lem:trw}, \ref{lem:trv} and~\ref{lem:trn},
\[
 3a^2+\frac{e(S)-k}{12}-\frac{Ma}4=\sum_{(x,y)\in D_2(S)}\sin^{-2}\vartheta_{xy}.
\]
Multiplying by $12$ gives \eqref{eq:double}.
\end{proof}
\noindent For the classical double point formula, which computes $\int_X[S]^2$ for an immersion with transverse double points, see \cite[Theorem~9.3]{Ful98}.

\section{Trianalytic surfaces under the assumption \texorpdfstring{$e\le96$}{e<=96}}\label{sec:area}
In this section, we prove that the normalization $i\colon S\to X$ of a trianalytic K3 surface satisfies $a>169/200$ (Proposition~\ref{prop:area}), and we define the thresholds $u_0\le u_S\le13/20$ used in Sections~\ref{sec:nef} and~\ref{sec:upper} (Lemma~\ref{lem:uS}). Throughout this section, $X$ is a compact hyper-K\"ahler fourfold with $e(X)\le96$, and we use Notation~\ref{not:structure} for some $\xi\in S^2$; by Lemma~\ref{lem:invariants}(b), $a$ and $k$ do not depend on $\xi$. Since $D_2(S)$, $\vartheta_{xy}$, $e(S)$ and $M$ do not depend on $\xi$ either, Proposition~\ref{prop:double} holds for every $\xi\in S^2$. For the normalization $i\colon S\to X$ of a trianalytic surface, put $\Xi(S):=\sum_{(x,y)\in D_2(S)}\sin^{-2}\vartheta_{xy}$.
By Lemma~\ref{lem:doublepoints}(b),(c), $\Xi(S)=2\sum_{\{x,y\}}\sin^{-2}\vartheta_{xy}$, where the sum runs over the unordered pairs $\{x,y\}$ with $(x,y)\in D_2(S)$; since $\sin^{-2}\vartheta_{xy}\ge1$, we get $\Xi(S)=0$ or $\Xi(S)\ge2$.

\begin{lemma}\label{lem:notflat}
Let $i\colon S\to X$ be the normalization of a trianalytic surface such that $S$ is a K3 surface. Then $\nabla^N$ is not flat.
\end{lemma}
\begin{proof}
Assume that $\nabla^N$ is flat. Since $\pi_1(S)=1$, $N$ has a global $\nabla^N$-parallel frame, so $N\cong\cO_S^{\oplus2}$ holomorphically, $k=0$, and $\Pi_N$ is constant in this frame. Let $\Phi^N$ be the component of $i^*\Phi$ in $A^{0,1}(S,\Sym^3N^\vee)$. Since the decomposition $i^*\Omega^1_X=\Omega^1_S\oplus N^\vee$ is holomorphic, $\bar\partial\Phi^N=0$, and since $H^1(S,\cO_S)=0$, $\Phi^N=\bar\partial G$ for a section $G$ of $\Sym^3N^\vee\cong\cO_S^{\oplus4}$. Hence the integrand of $b_N=\cB_{\mathrm{NNN}}$ is $-\frac12\sigma_S\wedge\bar\partial\bigl(\sum\Pi^{kl}\Pi^{mn}\Pi^{rs}G_{kmr}\Phi^N_{lns}\bigr)$, which is exact, so $b_N=0$. Proposition~\ref{prop:curv}(b) gives $3Ma=24$, i.e.\ $a=8/M$. Proposition~\ref{prop:double} gives $12\Xi(S)=36a^2-24+24=2304/M^2$, i.e.\ $\Xi(S)=192/M^2$. By Corollary~\ref{cor:range}(b), $M^2>96$, so $0<\Xi(S)<2$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:k4}
Let $i\colon S\to X$ be the normalization of a trianalytic surface such that $S$ is a K3 surface. Then $k\ge4$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:immersion}(b), the form part of $R_N$ is of type $(1,1)$ for $I^S_{\xi'}$ for every $\xi'\in S^2$, hence it is anti-self-dual, and $\Lambda_{i^*\omega_I}R_N=0$. Thus $(N,i^*g)$ is Einstein--Hermitian with factor $0$, and every holomorphic section of $N$ is $\nabla^N$-parallel \cite[Chapter~III, Theorem~1.9]{Kob87}. By the proof of Lemma~\ref{lem:holonomy}, $\Hol(\nabla^N)$ acts on $N_y\cong\HH$ by right multiplications by unit quaternions, hence freely on $N_y\setminus\{0\}$. A nonzero parallel section is fixed by $\Hol(\nabla^N)$; hence $\Hol(\nabla^N)=1$ and $\nabla^N$ is flat, contradicting Lemma~\ref{lem:notflat}. Hence $H^0(S,N)=0$. Since $N\cong N^\vee$ via $\sigma$ and $K_S\cong\cO_S$, Serre duality gives $H^2(S,N)\cong H^0(S,N)^\vee=0$. Since $c_1(N)=0$, the Riemann--Roch theorem gives $4-k=\chi(S,N)=-h^1(S,N)\le0$.
\end{proof}
\noindent For the vanishing of holomorphic sections of Hermitian--Einstein bundles with zero mean curvature, see \cite[Chapter~III, Theorem~1.9]{Kob87}.

\begin{proposition}\label{prop:area}
Let $i\colon S\to X$ be the normalization of a trianalytic surface such that $S$ is a K3 surface. Then $a>169/200$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:k4}, $k\ge4$. If $k\ge17$, then \eqref{eq:curv3} and $e(S)=24$ give $a\ge(24+3k)/(3M)\ge25/M>4/3>169/200$ by Corollary~\ref{cor:range}(b).

Let $4\le k\le16$, and put $a_k:=(24+3k)/(3M)$ and $Q_k(x):=36x^2-3Mx+24-k$. By \eqref{eq:curv3}, $a\ge a_k$, and by Proposition~\ref{prop:double}, $Q_k(a)=12\Xi(S)\ge0$. Since $(24+3k)^2-324k=9(k-4)(k-16)\le0$ and $M^2\ge976/3>324$ by Corollary~\ref{cor:range}(b),
\[
 Q_k(a_k)=4\Bigl(\frac{(24+3k)^2}{M^2}-k\Bigr)<0 .
\]
Hence $Q_k$ has two real roots, $a_k$ lies strictly between them, and $a$ is at least the larger root $r_k(M):=(3M+(9M^2-144(24-k))^{1/2})/72$. The function $r_k(M)$ is increasing in $M$ and in $k$, and $M^2\ge976/3$ by Corollary~\ref{cor:range}(b). Hence
\[
 a\ge r_4\bigl((976/3)^{1/2}\bigr)=\frac{\sqrt{183}+\sqrt3}{18}=\frac{\sqrt{61}+1}{6\sqrt3}>\frac{169}{200},
\]
where the last inequality is equivalent to $(31+\sqrt{61})/54>(169/200)^2$, i.e.\ $\sqrt{61}>54\cdot169^2/200^2-31$, which holds since $(54\cdot169^2/200^2-31)^2<61$.
\end{proof}

\begin{corollary}\label{cor:qS}
Let $i\colon S\to X$ be the normalization of a trianalytic surface, and put $q_S:=(e(S)+k)/a$. Then $q_S<39$.
\end{corollary}
\begin{proof}
By \eqref{eq:curv3}, $k\le Ma-e(S)/3$, hence $q_S\le M+2e(S)/(3a)$. If $S$ is a torus, then $e(S)=0$ and $q_S\le M<75/4$. If $S$ is a K3 surface, then Proposition~\ref{prop:area} and Corollary~\ref{cor:range}(b) give $q_S<75/4+16\cdot200/169<39$.
\end{proof}

\begin{definition}\label{def:dS}
Put $u_0:=(20/(3M))^{1/2}$. For the normalization $i\colon S\to X$ of a trianalytic surface, put $d_S:=(3M-e(S)/a)/5$.
\end{definition}

\begin{lemma}\label{lem:dS}
Let $i\colon S\to X$ be the normalization of a trianalytic surface in case \textup{(N2)} of Lemma~\ref{lem:holonomy}. Then $0\le k/a\le d_S\le3M/5$ and $d_S>0$.
\end{lemma}
\begin{proof}
By Corollary~\ref{cor:split-cover}, $e(S)+5k\le3Ma$, i.e.\ $k/a\le d_S$. Since $k\ge0$ by Proposition~\ref{prop:curv}(a) and $e(S)\ge0$ by Lemma~\ref{lem:immersion}(c), we get $0\le k/a\le d_S\le3M/5$. If $d_S=0$, then $k=0$ and $e(S)=3Ma>0$, so $S$ is a K3 surface and $\nabla^N$ is flat by Proposition~\ref{prop:curv}(a), contradicting Lemma~\ref{lem:notflat}.
\end{proof}

\begin{definition}\label{def:uS}
For the normalization $i\colon S\to X$ of a trianalytic surface, put $u_S:=13/20$ in case \textup{(N1)} of Lemma~\ref{lem:holonomy}, and $u_S:=\min\{13/20,2d_S^{-1/2}\}$ in case \textup{(N2)}.
\end{definition}

\begin{lemma}\label{lem:uS}
One has $u_0<13/20$, and $u_0\le u_S\le13/20$ for the normalization $i\colon S\to X$ of every trianalytic surface.
\end{lemma}
\begin{proof}
By Corollary~\ref{cor:range}(b), $u_0^2=20/(3M)<20/54<(13/20)^2$. In case \textup{(N2)}, Lemma~\ref{lem:dS} gives $2d_S^{-1/2}\ge2(3M/5)^{-1/2}=u_0$.
\end{proof}

\section{Nef classes on the projectivized tangent bundle}\label{sec:nef}
In this section, we prove that $B_s$ is K\"ahler for $0<s<u_0$ and nef for $s=u_0$ (Proposition~\ref{prop:globalnef}). For this, we prove a nefness statement on $\PP(i^*T_X)$ for the normalization $i\colon S\to X$ of every trianalytic surface (Proposition~\ref{prop:localnef}). Throughout this section, $X$ is a compact hyper-K\"ahler fourfold with $e(X)\le96$, and we use Notation~\ref{not:structure} with $\xi=\xi_1$ and Notation~\ref{not:E} with $h=[\omega_I]$.

\begin{notation}\label{not:twist}
Let $Y$ be a compact K\"ahler manifold, $W$ a holomorphic vector bundle of rank $r$ on $Y$ and $\delta\in H^{1,1}(Y,\RR)$. The $\RR$-twisted bundle $W\langle\delta\rangle$ is \emph{nef} if $Z_{W^\vee}+p_{W^\vee}^*\delta$ is nef on $\PP(W^\vee)$ \cite[\S8]{RT23}, and its Chern classes are $c_j(W\langle\delta\rangle):=\sum_l\binom{r-l}{j-l}c_l(W)\delta^{j-l}$. In particular, for a holomorphic vector bundle $V$ on $Y$, $V^\vee\langle\delta\rangle$ is nef if and only if $Z_V+p_V^*\delta$ is nef on $\PP(V)$. Direct sums and quotients of nef $\RR$-twisted bundles with the same twist are nef, and pullbacks of nef $\RR$-twisted bundles are nef \cite[Propositions~1.10 and~1.15]{DPS94}, \cite[\S8]{RT23}. For the normalization $i\colon S\to X$ of a trianalytic surface, put $E_S:=\PP(i^*T_X)$, $\pi_S:=p_{i^*T_X}$, $Z_S:=Z_{i^*T_X}$, $H_S:=\pi_S^*i^*h$, and let $i_E\colon E_S\to E$ be the finite morphism induced by $i$; then $i_E^*Z=Z_S$ and $i_E^*H=H_S$.
\end{notation}

\begin{lemma}\label{lem:dominate}
Let $Y$ be a compact K\"ahler manifold of dimension $m$ with a K\"ahler class $h_Y$, and $V$ a holomorphic vector bundle on $Y$. Assume that $\Sym^jV^\vee$ is $h_Y$-stable with $\int_Yc_1(\Sym^jV^\vee)h_Y^{m-1}=0$ for every $j\ge1$, and that $\int_Y\ell\wedge h_Y^{m-1}=0$ for every $\ell\in H^2(Y,\QQ)\cap H^{1,1}(Y)$. Then $p_V(W)\ne Y$ for every irreducible analytic subset $W\subsetneq\PP(V)$.
\end{lemma}
\begin{proof}
Assume $p_V(W)=Y$, and let $\cI_W$ be the ideal sheaf of $W$. For a general $y\in Y$, $W_y:=W\cap p_V^{-1}(y)$ is a nonempty proper subscheme of $\PP(V_y)$. By the Hilbert polynomial of $W_y$ and relative Serre vanishing, for $j\gg1$ the subsheaf $\mathcal G:=p_{V*}(\cI_W\otimes\cO_{\PP(V)}(j))\subset p_{V*}\cO_{\PP(V)}(j)=\Sym^jV^\vee$ satisfies $0<\rk\mathcal G<\rk\Sym^jV^\vee$. Since $c_1(\mathcal G)\in H^2(Y,\QQ)\cap H^{1,1}(Y)$, we have $\int_Yc_1(\mathcal G)h_Y^{m-1}=0$, so $\mu_{h_Y}(\mathcal G)=0=\mu_{h_Y}(\Sym^jV^\vee)$, contradicting the $h_Y$-stability of $\Sym^jV^\vee$.
\end{proof}
\noindent For a similar argument with symmetric powers of the cotangent bundle, see \cite[\S3.B]{AH21}.

\begin{lemma}\label{lem:rank2}
Let $i\colon S\to X$ be the normalization of a trianalytic surface. Let $V=T_S$ if $S$ is a K3 surface, or $V=N$ in case \textup{(N1)}, and put $t_V:=(12a/\int_Sc_2(V))^{1/2}$. Then $\int_Sc_2(V)>0$, and $2i^*h+sZ_V$ is nef on $\PP(V)$ for $0\le s\le t_V$.
\end{lemma}
\begin{proof}
Let $\nabla^V$ be the restriction of $\nabla$ to $V$; by Lemma~\ref{lem:immersion}(b), it is the Chern connection of $(V,i^*g)$.

If $V=T_S$, then $\int_Sc_2(V)=e(S)=24$, and $\nabla^V$ is the Levi-Civita connection of $i^*g$. As in the proof of Lemma~\ref{lem:holonomy}, $\Hol(\nabla^V)$ is contained in the group $G_y\cong\Sp(1)$ of right multiplications by unit quaternions on $T_yS\cong\HH$, and $\Hol(\nabla^V)$ is connected since $\pi_1(S)=1$. Assume $\Hol(\nabla^V)\ne G_y$. Then $\Hol(\nabla^V)\subset T_0=\{\cos t+\sin t\,\eta:t\in\RR\}$ for a unit imaginary quaternion $\eta$, so, by the Ambrose--Singer theorem, the curvature of $\nabla^V$ is $R_V(u,w)=\kappa_V(u,w)A_\eta$ for a real $2$-form $\kappa_V$, where $A_\eta(v)=v\eta$. Since $\sigma_S$ is a $\nabla^V$-parallel nowhere vanishing section of $K_S$, $i^*g$ is Ricci-flat. For an orthonormal basis $(f_1,\dots,f_4)$ of $T_yS$ and $v,w\in T_yS$, we get $0=\sum_lg(R_V(f_l,w)v,f_l)=\kappa_V(A_\eta v,w)$. Hence $\kappa_V=0$, $R_V=0$ and $e(S)=0$ by the Chern--Weil theory, a contradiction. Hence $\Hol(\nabla^V)=G_y\cong\Sp(1)$, and $(V,i^*g)$ is Einstein--Hermitian with factor $0$.

If $V=N$ in case \textup{(N1)}, then $\Hol^0(\nabla^V)\cong\Sp(1)$, so $\nabla^N$ is not flat and $k>0$ by Proposition~\ref{prop:curv}(a). As in the proof of Lemma~\ref{lem:k4}, $(V,i^*g)$ is Einstein--Hermitian with factor $0$.

In both cases, $\Hol^0(\nabla^V)\cong\Sp(1)\cong\SU(2)$ acts irreducibly on $\Sym^j(\CC^2)^\vee$, and $c_1(V)=0$. As in the proof of Lemma~\ref{lem:genericconseq}(d), $\Sym^jV^\vee$ is $i^*h$-stable with $\int_Sc_1(\Sym^jV^\vee)\,i^*h=0$ for $j\ge1$. By Lemma~\ref{lem:genericconseq}(c) and Lemma~\ref{lem:dominate}, every irreducible analytic subset $W\subsetneq\PP(V)$ lies over a proper analytic subset of $S$, hence, since $S$ contains no compact curve, in a fibre $p_V^{-1}(y)\cong\PP^1$.

For $s>0$ small, $2i^*h+sZ_V$ is K\"ahler. Since $p_{V*}Z_V=1$, $p_{V*}Z_V^2=-c_1(V)=0$ and $p_{V*}Z_V^3=-c_2(V)$, we have $\int_{\PP(V)}(2i^*h+sZ_V)^3=12as-s^3\int_Sc_2(V)$, which is positive for $0<s<t_V$, and the restriction to every fibre is $sZ_V|_{\PP^1}>0$. By Theorem~\ref{thm:dp}, $2i^*h+sZ_V$ is K\"ahler for $0<s<t_V$, hence nef for $0\le s\le t_V$.
\end{proof}

\begin{proposition}\label{prop:localnef}
Let $i\colon S\to X$ be the normalization of a trianalytic surface, and put $C_S:=2H_S+u_SZ_S$. Then $C_S$ is nef on $E_S$, and $(i^*T_X)\langle2i^*h/u_S\rangle$ is nef.
\end{proposition}
\begin{proof}
By Notation~\ref{not:twist}, $C_S$ is nef if and only if $(i^*T_X)^\vee\langle2i^*h/u_S\rangle$ is nef. We have $i^*T_X=T_S\oplus N$ holomorphically, and it suffices to prove that $T_S^\vee\langle2i^*h/u_S\rangle$ and $N^\vee\langle2i^*h/u_S\rangle$ are nef, i.e.\ that $2i^*h+u_SZ_V$ is nef on $\PP(V)$ for $V\in\{T_S,N\}$.

If $S$ is a torus, then $T_S\cong\cO_S^{\oplus2}$, $\PP(T_S)\cong S\times\PP^1$ and $2i^*h+sZ_{T_S}$ is nef for all $s\ge0$. If $S$ is a K3 surface, then $t_{T_S}=(a/2)^{1/2}>13/20\ge u_S$ by Proposition~\ref{prop:area} and Lemma~\ref{lem:uS}, and Lemma~\ref{lem:rank2} applies.

In case \textup{(N1)}, $k\le Ma$ by \eqref{eq:curv3}, so $t_N\ge(12/M)^{1/2}>(12\cdot4/75)^{1/2}>13/20=u_S$, and Lemma~\ref{lem:rank2} applies.

In case \textup{(N2)}, let $j\colon S'\to S$ and $j^*N=L\oplus L'$ with $L'\cong L^{-1}$ be as in Lemma~\ref{lem:holonomy} for $\xi=\xi_1$, and put $h':=j^*i^*h$ and $\ell:=c_1(L)\in H^2(S',\ZZ)\cap H^{1,1}(S')$. Then $\int_{S'}h'^2=\deg j\cdot a$, $\int_{S'}\ell^2=-\int_{S'}c_2(j^*N)=-\deg j\cdot k$, and $\int_{S'}h'\ell=0$ by Lemma~\ref{lem:genericconseq}(c). By Lemma~\ref{lem:dS}, $k\le d_Sa$, and $u_S\le2d_S^{-1/2}$ gives $u_S^2k\le4a$. Hence $\int_{S'}(2h'\pm s\ell)^2=\deg j\cdot(4a-s^2k)>0$ for $0\le s<u_S$. Since $S'$ contains no compact curve, Theorem~\ref{thm:dp} shows that $2h'\pm s\ell$ is K\"ahler for $0\le s<u_S$, so $2h'\pm u_S\ell$ is nef. Since $Z_{L^{\pm1}}=\mp\ell$ on $\PP(L^{\pm1})\cong S'$, the twisted bundles $L^{\mp1}\langle2h'/u_S\rangle$ are nef, hence so is $j^*N^\vee\langle2h'/u_S\rangle\cong L^{-1}\langle2h'/u_S\rangle\oplus L\langle2h'/u_S\rangle$.

It remains to descend nefness along $j$. Let $j_P\colon\PP(j^*N)\to\PP(N)$ be the finite \'etale morphism induced by $j$, put $\alpha_N:=Z_N+p_N^*(2i^*h/u_S)$, and fix a K\"ahler form $\omega$ on $\PP(N)$. Since $\deg j\le2$, $j_P$ is a Galois covering; let $G_P$ be its group of deck transformations. Since $j_P^*\alpha_N=Z_{j^*N}+p_{j^*N}^*(2h'/u_S)$ is nef, for every $\epsilon\in\RR_{>0}$ the class $j_P^*(\alpha_N+\epsilon[\omega])$ contains a K\"ahler form $\theta_\epsilon$. The form $|G_P|^{-1}\sum_{\gamma\in G_P}\gamma^*\theta_\epsilon$ is a $G_P$-invariant K\"ahler form in $j_P^*(\alpha_N+\epsilon[\omega])$, hence equal to $j_P^*\theta'_\epsilon$ for a K\"ahler form $\theta'_\epsilon$ on $\PP(N)$. Since $j_{P*}j_P^*=\deg j$ on $H^2(\PP(N),\RR)$, we get $[\theta'_\epsilon]=\alpha_N+\epsilon[\omega]$. Hence $\alpha_N$ is nef, i.e.\ $N^\vee\langle2i^*h/u_S\rangle$ is nef.

Finally, $\sigma$ induces $i^*T_X\cong(i^*T_X)^\vee$, so $(i^*T_X)\langle2i^*h/u_S\rangle$ is nef.
\end{proof}

\begin{lemma}\label{lem:subvarE}
Let $W\subsetneq E$ be an irreducible analytic subset. Then $\pi(W)$ is a point or a trianalytic surface. In particular, $E$ contains no prime divisor.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:genericconseq}(a),(d), Lemma~\ref{lem:dominate} applies to $(X,T_X,h)$, so $\pi(W)\ne X$. By Lemma~\ref{lem:genericconseq}(b), $\pi(W)$ is a point or a trianalytic surface. Since $\dim\pi^{-1}(\pi(W))\le5<6$, $E$ contains no prime divisor.
\end{proof}

\begin{lemma}\label{lem:G}
For $s\in\RR$, $\int_EB_s^7=G(s):=560s^3-84Ms^5+\nu s^7$.
\end{lemma}
\begin{proof}
Since $Z^4=-c_2Z^2-c_4$, we have $\pi_*Z^3=1$, $\pi_*Z^4=\pi_*Z^6=0$, $\pi_*Z^5=-c_2$ and $\pi_*Z^7=c_2^2-c_4$. Hence $\int_EB_s^7=\binom73\,2^4s^3-\binom75\,2^2Ms^5+\nu s^7$.
\end{proof}

\begin{proposition}\label{prop:globalnef}
The following hold.
\begin{enumerate}
\item For $0<s<u_0$, the class $B_s$ is K\"ahler, and $B_{u_0}$ is nef.
\item $f(s)=G(s)$ for $0\le s\le u_0$, and $G(u_0)>0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) For $s>0$ small, $B_s$ is K\"ahler. Let $0<s<u_0$ and let $W\subset E$ be an irreducible analytic subset with $\dim W>0$. If $W=E$, then $\int_EB_s^7=s^3(560-84Ms^2)+\nu s^7>0$, since $84Mu_0^2=560$ and $\nu>0$ (Corollary~\ref{cor:range}(c)). If $\pi(W)$ is a point, then $B_s|_W=sZ|_W$ and $Z$ is the hyperplane class on $\pi^{-1}(\pi(W))\cong\PP^3$, so $\int_WB_s^{\dim W}>0$. If $\pi(W)=i(S)$ for the normalization $i\colon S\to X$ of a trianalytic surface, choose an irreducible analytic subset $W'\subset E_S$ with $i_E(W')=W$. Choose $s'\in(0,s)$ such that $2H_S+s'Z_S$ is K\"ahler, and write $s=(1-\lambda_s)s'+\lambda_su_S$ with $\lambda_s\in(0,1)$, using $s<u_0\le u_S$ (Lemma~\ref{lem:uS}). Then $i_E^*B_s=(1-\lambda_s)(2H_S+s'Z_S)+\lambda_sC_S$ is K\"ahler by Proposition~\ref{prop:localnef}, hence $\int_WB_s^{\dim W}=\deg(W'\to W)^{-1}\int_{W'}(i_E^*B_s)^{\dim W}>0$. By Lemma~\ref{lem:subvarE}, these are all cases. Hence $B_s\in\mathcal P_E$ for $0<s<u_0$, and Theorem~\ref{thm:dp} shows that $B_s$ is K\"ahler for $0<s<u_0$. Thus $B_{u_0}$ is nef.

(b) The class $B_0=2H$ is nef. By (a), $B_s$ is nef for $0\le s\le u_0$, and Theorem~\ref{thm:boucksom}(c) and Lemma~\ref{lem:G} give $f(s)=\int_EB_s^7=G(s)$. Since $84Mu_0^2=560$, $G(u_0)=\nu u_0^7>0$ by Corollary~\ref{cor:range}(c).
\end{proof}
\noindent For the numerical criterion along a path of classes, see \cite[Main Theorem~0.1]{DP04}.

\section{An upper bound for the volume}\label{sec:upper}
In this section, we prove $70-8\int_0^\infty f(s)\,ds>130/21609$ (Proposition~\ref{prop:upper}). Throughout this section, $X$ is a compact hyper-K\"ahler fourfold with $e(X)\le96$, and we use Notation~\ref{not:structure} with $\xi=\xi_1$, Notation~\ref{not:E} with $h=[\omega_I]$, Definitions~\ref{def:dS} and~\ref{def:uS} and Notation~\ref{not:twist}. Put $\tau:=\sup\{s\in\RR_{>0}:B_s\text{ is big}\}\in(0,\infty]$, and $\Psi(s):=f(s)-G(s)$ for $s\in\RR_{\ge0}$.

\subsection{Fujita approximations}
\begin{lemma}\label{lem:tau}
The following hold.
\begin{enumerate}
\item One has $\tau>u_0$, and $B_s$ is big if and only if $0<s<\tau$.
\item The function $f$ is of class $C^1$ on $(0,\tau)$, and $f(s)=0$ for $s\ge\tau$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $s>0$ small, $B_s$ is K\"ahler, hence big. If $B_{s'}$ is big and $0<s<s'$, then $B_s=\frac s{s'}B_{s'}+(1-\frac s{s'})2H$ is big, since $2H$ is nef. Since the big cone is open, $\{s>0:B_s\text{ big}\}=(0,\tau)$. By Proposition~\ref{prop:globalnef}, $B_{u_0}$ is nef and $\int_EB_{u_0}^7=G(u_0)>0$, so $B_{u_0}$ is big by Theorem~\ref{thm:boucksom}(b),(c), and $\tau>u_0$.

(b) By (a) and Theorem~\ref{thm:tosatti}(b), $f$ is of class $C^1$ on $(0,\tau)$. By (a) and Theorem~\ref{thm:boucksom}(b), $f(s)=0$ for $s\ge\tau$.
\end{proof}

\begin{definition}\label{def:fujita}
Let $s\in(0,\tau)$. A \emph{Fujita approximation} of $B_s$ is a triple $(\mu,P,\Gamma)$, where $\mu\colon\tilde E\to E$ is a modification with $\tilde E$ a compact K\"ahler manifold, $P$ is a K\"ahler class on $\tilde E$, and $\Gamma=\sum_im_i\Gamma_i$ is an effective $\RR$-divisor with $m_i>0$ and $\Gamma_i$ prime, such that $\mu^*B_s=P+\{\Gamma\}$. We omit $\mu^*$ in formulas, put $R:=P-2H=sZ-\{\Gamma\}$, and for a class $\beta$ on $\tilde E$ we write $\int_{\Gamma_i}\beta:=\int_{\tilde E}\beta\wedge\{\Gamma_i\}$.
\end{definition}
\noindent By Lemma~\ref{lem:tau}(a) and Theorem~\ref{thm:fujita}, for every $s\in(0,\tau)$ there are Fujita approximations $(\mu_n,P_n,\Gamma_n)$ of $B_s$, $n\in\ZZ_{\ge1}$, with $\lim_n\int_{\tilde E_n}P_n^7=f(s)$.

\begin{lemma}\label{lem:Gammai}
Let $(\mu,P,\Gamma)$ be a Fujita approximation of $B_s$ and $\Gamma_i$ a prime component of $\Gamma$. Then the following hold.
\begin{enumerate}
\item The set $(\pi\circ\mu)(\Gamma_i)$ is a point or a trianalytic surface; in particular, $\Gamma_i$ is $\mu$-exceptional.
\item If $(\pi\circ\mu)(\Gamma_i)=i(S)$ for the normalization $i\colon S\to X$ of a trianalytic surface, then there are a compact K\"ahler manifold $\hat\Gamma_i$, a bimeromorphic morphism $r_i\colon\hat\Gamma_i\to\Gamma_i$ and a morphism $\varpi_i\colon\hat\Gamma_i\to E_S$ with $i_E\circ\varpi_i=\mu\circ r_i$. Moreover, $\int_{\Gamma_i}\beta=\int_{\hat\Gamma_i}r_i^*\beta$ for every $\beta\in H^{12}(\tilde E,\RR)$.
\item Let $l\in\ZZ_{\ge0}$ be odd and $A_1,\dots,A_{7-l}\in\{Z,\{\Gamma_1\},\{\Gamma_2\},\dots\}$. Then $\int_{\tilde E}H^l\wedge A_1\wedge\dots\wedge A_{7-l}=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:subvarE}, $\mu(\Gamma_i)$ is not a divisor, so $\Gamma_i$ is $\mu$-exceptional, and $\pi(\mu(\Gamma_i))$ is a point or a trianalytic surface.

(b) Let $r_i\colon\hat\Gamma_i\to\Gamma_i$ be a resolution of singularities obtained as the strict transform of $\Gamma_i$ under a composite of blowups of $\tilde E$ along smooth centers; then $\hat\Gamma_i$ is a compact K\"ahler manifold. The morphism $\pi\circ\mu\circ r_i\colon\hat\Gamma_i\to i(S)$ is surjective and $\hat\Gamma_i$ is normal, so it factors through the normalization $i\colon S\to i(S)$. Since $E_S=S\times_XE$, we obtain $\varpi_i$. Since $r_i$ is bimeromorphic, $(\iota_i\circ r_i)_*[\hat\Gamma_i]=[\Gamma_i]$ for the inclusion $\iota_i\colon\Gamma_i\to\tilde E$, and $[\Gamma_i]$ is Poincar\'e dual to $\{\Gamma_i\}$; this gives the last assertion.

(c) Put $\eta:=A_1\wedge\dots\wedge A_{7-l}$. The classes $Z$ and $\{\Gamma_j\}$ are integral of type $(1,1)$, so $(\pi\circ\mu)_*\eta\in H^{8-2l}(X,\QQ)\cap H^{4-l,4-l}(X,I)$. By the projection formula and Lemma~\ref{lem:genericconseq}(a), $\int_{\tilde E}H^l\wedge\eta=\int_Xh^l\wedge(\pi\circ\mu)_*\eta=0$.
\end{proof}

\begin{lemma}\label{lem:mixed}
Let $s\in(0,\tau)$ and let $(\mu_n,P_n,\Gamma_n)$ be Fujita approximations of $B_s$ with $\lim_n\int P_n^7=f(s)$. Then $\lim_n\int_{\tilde E_n}H\wedge P_n^6=\frac17D\!\vol_{B_s}(H)$.
\end{lemma}
\begin{proof}
Let $\delta\in\RR_{>0}$. By Lemma~\ref{lem:vol-monotone}, $\vol_E(B_s\pm\delta H)\ge\vol(\mu_n^*B_s\pm\delta H)\ge\vol(P_n\pm\delta H)$. Since $P_n$ and $H$ are nef, $\vol(P_n+\delta H)=\int(P_n+\delta H)^7\ge\int P_n^7+7\delta\int HP_n^6$, and Theorem~\ref{thm:tosatti}(a) gives $\vol(P_n-\delta H)\ge\int P_n^7-7\delta\int HP_n^6$. Letting $n\to\infty$,
\[
 \frac{f(s)-\vol(B_s-\delta H)}{7\delta}\le\liminf_n\int HP_n^6\le\limsup_n\int HP_n^6\le\frac{\vol(B_s+\delta H)-f(s)}{7\delta}.
\]
Letting $\delta\to0^+$ and using Theorem~\ref{thm:tosatti}(b) gives the assertion.
\end{proof}
\noindent For the analogous statement for line bundles, see \cite[Theorem~A]{BFJ09}.

\subsection{The first-order identity}
\begin{lemma}\label{lem:moments}
Let $(\mu,P,\Gamma)$ be a Fujita approximation of $B_s$. Put $U(P):=-Ms^5-\int H^2R^5$, and for a prime component $\Gamma_i$ and $0\le j\le4$ put
\[
 v_{i,j}:=\int_{\Gamma_i}H^2(sZ)^{4-j}R^j,\qquad U_i:=\sum_{j=1}^4v_{i,j}.
\]
Then the following hold.
\begin{enumerate}
\item $\int H^4R^3=s^3$, $\int H^3R^4=\int HR^6=0$, and $\int H\wedge P^6=160s^3-12Ms^5-12U(P)$.
\item $v_{i,0}=0$, $v_{i,j}\ge0$ for $1\le j\le4$, and $U(P)=\sum_im_iU_i\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:Gammai}(a), $\dim(\pi\circ\mu)(\Gamma_i)\le2$, so $H^3\wedge\{\Gamma_i\}=0$. Hence $\int H^4R^3=s^3\int_EH^4Z^3=s^3\int_Xh^4\pi_*Z^3=s^3$. By Lemma~\ref{lem:Gammai}(c), $\int H^3R^4=\int HR^6=0$. Since $H^5=0$ and $P=2H+R$, $\int HP^6=12\int H^2R^5+160\int H^4R^3$.

(b) Since $H^2Z^4$ is pulled back from $E$ and $\mu_*\{\Gamma_i\}=0$, $v_{i,0}=0$. If $(\pi\circ\mu)(\Gamma_i)$ is a point, then $H|_{\Gamma_i}=0$ and $v_{i,j}=0$. Otherwise, by Lemma~\ref{lem:Gammai}(b), $v_{i,j}=\int_{\hat\Gamma_i}H^2(sZ)^{4-j}R^j$, and $H=\varpi_i^*H_S$ satisfies $H^3=0$ on $\hat\Gamma_i$; hence $H^2R^j=H^2P^j$ and $H^2Z^{4-j}=H^2(Z+cH)^{4-j}$ on $\hat\Gamma_i$ for every $c\in\RR$. For $c\gg0$, $Z_S+cH_S$ is K\"ahler on $E_S$, so $v_{i,j}=s^{4-j}\int_{\hat\Gamma_i}H^2(Z+cH)^{4-j}P^j\ge0$ as an integral of a product of nef classes. Finally, $\int H^2(sZ)^5=s^5\int_Xh^2\pi_*Z^5=-Ms^5$ by Lemma~\ref{lem:G}, so
\[
 U(P)=\int H^2\bigl((sZ)^5-R^5\bigr)=\int H^2\{\Gamma\}\sum_{j=0}^4(sZ)^{4-j}R^j=\sum_im_iU_i .
\qedhere\]
\end{proof}

\begin{lemma}\label{lem:U}
Let $s\in(0,\tau)$, and put $U(s):=\frac1{12}(160s^3-12Ms^5-\frac17D\!\vol_{B_s}(H))$ and $U_{\max}(s):=\frac{40}3s^3-Ms^5$. Then $\lim_nU(P_n)=U(s)$ for every sequence of Fujita approximations $(\mu_n,P_n,\Gamma_n)$ of $B_s$ with $\lim_n\int P_n^7=f(s)$, and $0\le U(s)\le U_{\max}(s)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:moments}(a), $U(P_n)=\frac1{12}(160s^3-12Ms^5-\int HP_n^6)$, and Lemma~\ref{lem:mixed} gives $\lim_nU(P_n)=U(s)$. By Lemma~\ref{lem:moments}(b), $U(P_n)\ge0$. Since $H$ and $P_n$ are nef, $\int HP_n^6\ge0$, hence $U(P_n)\le U_{\max}(s)$.
\end{proof}

\begin{proposition}\label{prop:ode}
The following hold.
\begin{enumerate}
\item $s\Psi'(s)-7\Psi(s)=168\,U(s)$ for $0<s<\tau$.
\item $\Psi(s)=0$ for $0<s\le u_0$, and $\Psi(s)\ge0$ for $0<s<\tau$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let $s\in(0,\tau)$. By Lemma~\ref{lem:tau}(a) and Theorem~\ref{thm:tosatti}(b), $\vol$ is differentiable at the big class $B_s=2H+sZ$, and $f'(s)=D\!\vol_{B_s}(Z)$. Since $\vol(cB_s)=c^7f(s)$ for $c\in\RR_{>0}$, we get $7f(s)=D\!\vol_{B_s}(B_s)=2D\!\vol_{B_s}(H)+sf'(s)$. By the definition of $U(s)$, $2D\!\vol_{B_s}(H)=14(160s^3-12Ms^5-12U(s))$, hence $7f(s)-sf'(s)=14(160s^3-12Ms^5-12U(s))$. By Lemma~\ref{lem:G}, $7G(s)-sG'(s)=14(160s^3-12Ms^5)$. Subtracting gives (a).

(b) By Proposition~\ref{prop:globalnef}(b), $\Psi=0$ on $(0,u_0]$. By Lemma~\ref{lem:tau}(a), $u_0<\tau$. For $s\in[u_0,\tau)$, (a) and Lemma~\ref{lem:U} give $(s^{-7}\Psi)'(s)=168s^{-8}U(s)\ge0$, so $\Psi(s)\ge(s/u_0)^7\Psi(u_0)=0$.
\end{proof}

\subsection{Exceptional divisors over trianalytic surfaces}
For $s\in(0,\tau)$, a Fujita approximation $(\mu,P,\Gamma)$ of $B_s$ and a prime component $\Gamma_i$ of $\Gamma$, put $\Psi_i:=-\sum_{j=0}^6\int_{\Gamma_i}B_s^{6-j}P^j$. For $2\le l\le5$ and $x\in\RR$, put $\beta_l(x):=4(x-1)((6-l)x+l+1)$.

\begin{notation}\label{not:exc}
Let $s\in(0,\tau)$, $(\mu,P,\Gamma)$ a Fujita approximation of $B_s$, and $\Gamma_i$ a prime component of $\Gamma$ with $(\pi\circ\mu)(\Gamma_i)=i(S)$ for the normalization $i\colon S\to X$ of a trianalytic surface. On $\hat\Gamma_i$ (Lemma~\ref{lem:Gammai}(b)), we write $H$, $Z$, $B_s$ and $P$ for the pullbacks of these classes, and we put $C:=\varpi_i^*C_S=2H+u_SZ$ (Proposition~\ref{prop:localnef}), $v_j:=v_{i,j}$ for $0\le j\le4$, and $w_j:=\int_{\hat\Gamma_i}C^{6-j}P^j$ for $0\le j\le6$. Put $t:=s/u_S$ and $b:=2(t-1)$.
\end{notation}

\begin{lemma}\label{lem:Psii}
Let $s\in(0,\tau)$, $(\mu,P,\Gamma)$ a Fujita approximation of $B_s$ and $\Gamma_i$ a prime component of $\Gamma$. Then the following hold.
\begin{enumerate}
\item $\int_{\tilde E}P^7-G(s)=\sum_im_i\Psi_i$.
\item If $(\pi\circ\mu)(\Gamma_i)$ is a point, then $\Psi_i\le0$ and $U_i=0$.
\item In Notation~\ref{not:exc}, $w_j\ge0$ for $0\le j\le6$, and $\Psi_i\le0$ if $s\le u_S$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $P-\mu^*B_s=-\{\Gamma\}$, we have $P^7-\mu^*B_s^7=-\{\Gamma\}\wedge\sum_{j=0}^6\mu^*B_s^{6-j}P^j$, and $\int_{\tilde E}\mu^*B_s^7=\int_EB_s^7=G(s)$ by Lemma~\ref{lem:G}.

(b) Let $o:=(\pi\circ\mu)(\Gamma_i)$. Then $H|_{\Gamma_i}=0$, so $v_{i,j}=0$ and $U_i=0$. Let $r\colon\tilde\Gamma\to\Gamma_i$ be a resolution of singularities. As in Lemma~\ref{lem:Gammai}(b), $\int_{\Gamma_i}B_s^{6-j}P^j=\int_{\tilde\Gamma}(r^*\mu^*B_s)^{6-j}(r^*P)^j$. Here $r^*\mu^*B_s=s\,r^*\mu^*Z$ is $s$ times the pullback of the hyperplane class of $\pi^{-1}(o)\cong\PP^3$, and $r^*P$ is the pullback of a K\"ahler class; both are nef, so $\int_{\Gamma_i}B_s^{6-j}P^j\ge0$ and $\Psi_i\le0$.

(c) By Proposition~\ref{prop:localnef}, $C=\varpi_i^*C_S$ is nef on $\hat\Gamma_i$, and $P$ is nef on $\hat\Gamma_i$; hence $w_j\ge0$. If $s\le u_S$, then $B_s=\varpi_i^*i_E^*B_s=(1-s/u_S)\,2H+(s/u_S)\,C$ is nef on $\hat\Gamma_i$, and Lemma~\ref{lem:Gammai}(b) gives $\int_{\Gamma_i}B_s^{6-j}P^j=\int_{\hat\Gamma_i}B_s^{6-j}P^j\ge0$; hence $\Psi_i\le0$.
\end{proof}

\begin{lemma}\label{lem:Psiformula}
In Notation~\ref{not:exc}, assume $s>u_S$. Then
\[
 \Psi_i=-\sum_{j=0}^6t^{6-j}w_j+\sum_{j=1}^4\Bigl(\sum_{l=j+1}^5\beta_l(t)\Bigr)v_j .
\]
\end{lemma}
\begin{proof}
On $\hat\Gamma_i$ we have $H^3=0$ and $B_s=tC-bH$. Expanding $C=2H+u_SZ$ and $P=2H+R$, and using $v_0=0$, $H^3=0$ and Lemma~\ref{lem:Gammai}(c) for the integrals with an odd power of $H$, we get, for $0\le j\le4$ and $1\le j'\le4$,
\[
 \int_{\Gamma_i}H^2C^{4-j}P^j=t^{j-4}v_j,\qquad
 \int_{\Gamma_i}HC^{5-j'}P^{j'}=2(5-j')t^{j'-4}v_{j'}+2j't^{j'-5}v_{j'-1},
\]
and $\int_{\Gamma_i}HC^5=0$, $\int_{\Gamma_i}HP^5=10v_4$. By the binomial expansion of $(tC-bH)^{6-j}$,
\[
 \int_{\Gamma_i}B_s^{6-j}P^j=t^{6-j}w_j-b(6-j)t^{5-j}\int_{\Gamma_i}HC^{5-j}P^j+b^2\tbinom{6-j}2t^{4-j}\int_{\Gamma_i}H^2C^{4-j}P^j .
\]
Hence the coefficient of $v_j$ in $\Psi_i$ for $1\le j\le4$ is $2bt(6-j)(5-j)-\frac{b^2}2(6-j)(5-j)+2b(j+1)(5-j)=b(5-j)((6-j)t+j+8)$, and $b(5-j)((6-j)t+j+8)=\sum_{l=j+1}^5\beta_l(t)$.
\end{proof}

\begin{lemma}\label{lem:w12}
In Notation~\ref{not:exc}, with $q_S=(e(S)+k)/a$ as in Corollary~\ref{cor:qS},
\[
 w_1=t^{-3}(40-q_Su_S^2)v_1,\qquad w_2=t^{-2}(24-q_Su_S^2)v_2+32t^{-3}v_1 .
\]
\end{lemma}
\begin{proof}
Let $\varpi_{i*}\colon H^*(\hat\Gamma_i,\RR)\to H^{*-2}(E_S,\RR)$ be the Gysin map. Then $\varpi_{i*}1=0$ and $\varpi_{i*}R=\delta_1\in\RR$. The class $\varpi_{i*}R^2$ is a real combination of classes in $H^2(E_S,\QQ)\cap H^{1,1}(E_S)=\QQ Z_S\oplus\pi_S^*(H^2(S,\QQ)\cap H^{1,1}(S))$, so $\varpi_{i*}R^2=\delta_2Z_S+\pi_S^*\ell_2$ with $\delta_2\in\RR$ and $\int_Si^*h\wedge\ell_2=0$ by Lemma~\ref{lem:genericconseq}(c). By the projection formula and $\pi_{S*}Z_S^3=1$, we get $v_1=\delta_1as^3$ and $v_2=\delta_2as^2$. Since $c_2(i^*T_X)=q_S\,i^*h^2$ in $H^4(S,\RR)$, we have $\pi_{S*}Z_S^4=0$ and $\pi_{S*}Z_S^5=-q_S\,i^*h^2$, hence
\[
 \int_{E_S}C_S^5=au_S^3(40-q_Su_S^2),\qquad\int_{E_S}C_S^4Z_S=au_S^2(24-q_Su_S^2),\qquad\int_{E_S}C_S^4H_S=8au_S^3,
\]
and $\pi_{S*}C_S^4=8u_S^3\,i^*h$, so $\int_{E_S}C_S^4\pi_S^*\ell_2=0$. Since $\varpi_{i*}P=\delta_1$ and $\varpi_{i*}P^2=\delta_2Z_S+\pi_S^*\ell_2+4\delta_1H_S$, the projection formula gives the assertion.
\end{proof}

\begin{lemma}\label{lem:w3}
In Notation~\ref{not:exc}, $w_3\ge(8-q_Su_S^2)t^{-1}v_3+24t^{-2}v_2$.
\end{lemma}
\begin{proof}
Let $V:=i^*T_X$ and $Q:=\pi_S^*V/\cO_{E_S}(-1)$, of rank $3$. By Proposition~\ref{prop:localnef}, $V\langle2i^*h/u_S\rangle$ is nef; hence its quotient $Q\langle2H_S/u_S\rangle$ is nef, and so is its pullback to $\hat\Gamma_i$. By \cite[Corollary~8.2]{RT23}, $\int_{\hat\Gamma_i}c_3(Q\langle2H/u_S\rangle)\,\omega^3\ge0$ for every K\"ahler class $\omega$ on $\hat\Gamma_i$; since $P|_{\hat\Gamma_i}$ is a limit of K\"ahler classes, $\int_{\hat\Gamma_i}c_3(Q\langle2H/u_S\rangle)P^3\ge0$.

Put $z:=u_SZ$. From $c(Q)=c(V)(1-Z)^{-1}$, $c_1(V)=0$ and $c_2(V)=q_SH^2$, we get $c_1(Q)=Z$, $c_2(Q)=Z^2+q_SH^2$ and $c_3(Q)=Z^3+q_SH^2Z$. Since $H^3=0$ on $\hat\Gamma_i$,
\begin{gather*}
 u_S^3c_3(Q\langle2H/u_S\rangle)=z^3+2Hz^2+(4+q_Su_S^2)H^2z,\\
 C^3-u_S^3c_3(Q\langle2H/u_S\rangle)=4Hz^2+(8-q_Su_S^2)H^2z .
\end{gather*}
By Lemma~\ref{lem:Gammai}(c), $\int_{\hat\Gamma_i}H^2zP^3=t^{-1}v_3$ and $\int_{\hat\Gamma_i}Hz^2P^3=6\int_{\hat\Gamma_i}H^2z^2R^2=6t^{-2}v_2$. Pairing with $P^3$ gives the assertion.
\end{proof}
\noindent For the positivity of Chern classes of nef twisted bundles on compact K\"ahler manifolds, see \cite[\S8]{RT23}.

\subsection{The comparison inequality}
Put $\kappa:=800/3-57600/M^2$, and for $x\in\RR_{>0}$ put $\cK(x):=80(x-1)(x^3+6x^2+19x+9)/(3x^4)$.

\begin{lemma}\label{lem:zeta}
The following hold.
\begin{enumerate}
\item $16400/183\le\kappa\le4000/39$.
\item $\cK'(x)>0$ for $x\in[1,6/5]$.
\item There is a unique $\zeta\in(8/7,19/16)$ with $\cK(\zeta)=\kappa$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Corollary~\ref{cor:range}(b), $976/3\le M^2\le351$, and $\kappa$ is increasing in $M^2$; the values of $\kappa$ at $M^2=976/3$ and $M^2=351$ are $16400/183$ and $4000/39$.

(b) We have $\cK'(x)=-80(x+6)(5x^2-4x-6)/(3x^5)$, and $5x^2-4x-6\le5\cdot(6/5)^2-4-6<0$ for $x\in[1,6/5]$.

(c) We have $\cK(8/7)<16400/183$ and $\cK(19/16)>4000/39$. Hence (a), (b) and the intermediate value theorem give (c).
\end{proof}

\begin{proposition}\label{prop:comparison}
For $s\in[u_0,u_0\zeta]\cap(0,\tau)$, one has $0\le\Psi(s)\le\beta_5(s/u_0)\,U(s)$.
\end{proposition}
\begin{proof}
The lower bound is Proposition~\ref{prop:ode}(b). Let $(\mu_n,P_n,\Gamma_n)$ be Fujita approximations of $B_s$ with $\lim_n\int P_n^7=f(s)$ (Theorem~\ref{thm:fujita}). By Lemma~\ref{lem:Psii}(a) and Lemma~\ref{lem:moments}(b), $\int P_n^7-G(s)=\sum_im_i\Psi_i$ and $U(P_n)=\sum_im_iU_i$, where $\Gamma_n=\sum_im_i\Gamma_i$. Since $\lim_n\int P_n^7=f(s)$, we have $\Psi(s)=\lim_n(\int P_n^7-G(s))$, and Lemma~\ref{lem:U} gives $U(s)=\lim_nU(P_n)$. Hence it suffices to prove $\Psi_i\le\beta_5(s/u_0)U_i$ for every prime component $\Gamma_i$ of every Fujita approximation of $B_s$. Since $s\ge u_0$, $\beta_5(s/u_0)\ge0$. If $(\pi\circ\mu)(\Gamma_i)$ is a point, or if $s\le u_S$, this follows from Lemma~\ref{lem:Psii}, since $U_i\ge0$.

Assume that $(\pi\circ\mu)(\Gamma_i)=i(S)$ and $s>u_S$, and use Notation~\ref{not:exc}. Put $r_S:=u_S/u_0\ge1$ and $\rho:=u_0\zeta$; then $s/u_0=r_St$ and $1<t\le\rho/u_S=\zeta/r_S\le\zeta<6/5$ by Lemma~\ref{lem:zeta}(c). If $u_S=13/20$, put $\hat q_S:=39$ and $\gamma_S:=0$. If $u_S<13/20$, then we are in case \textup{(N2)} with $u_S=2d_S^{-1/2}$, and we put $\hat q_S:=d_S+e(S)/a$ and $\gamma_S:=8-\hat q_Su_S^2$. In both cases $q_S\le\hat q_S$, by Corollary~\ref{cor:qS} and Lemma~\ref{lem:dS}, and $w_3\ge\gamma_St^{-1}v_3$, by Lemma~\ref{lem:Psii}(c) and Lemma~\ref{lem:w3}.

By Lemma~\ref{lem:Psiformula}, Lemma~\ref{lem:w12} and $w_0,w_4,w_5,w_6\ge0$, we get $\Psi_i-\beta_5(r_St)U_i\le\sum_{j=1}^4D_jv_j$ with $D_4:=\beta_5(t)-\beta_5(r_St)$ and
\[
\begin{aligned}
 D_3&:=(12-4r_S^2-\gamma_S)t^2+(32-20r_S)t-20,\\
 D_2&:=(\hat q_Su_S^2-4r_S^2)t^2+(36-20r_S)t-36,\\
 D_1&:=(\hat q_Su_S^2-4r_S^2)t^2-20r_St-48 .
\end{aligned}
\]
Since $v_j\ge0$, it suffices to prove $D_j\le0$ for $1\le j\le4$. Since $\beta_5$ is increasing on $[1,\infty)$ and $r_S\ge1$, $D_4\le0$. We have $D_1-D_2=-36t-12<0$ and $D_2-D_3=(\hat q_Su_S^2+\gamma_S-12)t^2+4t-16$. If $u_S=13/20$, then $\hat q_Su_S^2-12=39\cdot169/400-12<5$ and $5t^2+4t-16<0$ for $t<6/5$. If $u_S<13/20$, then $\hat q_Su_S^2+\gamma_S-12=-4$. Hence $D_1<D_2<D_3$, and it suffices to prove $D_3\le0$.

We have $\gamma_S\le4$: if $u_S<13/20$, then $d_Su_S^2=4$ and $\gamma_S=4-u_S^2e(S)/a\le4$. By Corollary~\ref{cor:range}(b), $r_S^2\le(13/20)^2\cdot3M/20<(6/5)^2$. Hence $12-4r_S^2-\gamma_S>0$ and $32-20r_S>0$, so $D_3$ is increasing in $t>0$, and since $r_S\rho/u_S=\zeta$,
\[
 D_3\le(12-\gamma_S)(\rho/u_S)^2+32\,\rho/u_S-4\zeta^2-20\zeta-20 .
\]

Case $u_S=13/20$. By $\cK(\zeta)=\kappa$ and $u_0^4=400/(9M^2)=(800/3-\kappa)/1296$, we get $\rho^4=\frac5{243}p_0(\zeta)$ with $p_0(x):=9x^4-5x^3-13x^2+10x+9$. Since $(x+1)p_0'(x)-4p_0(x)=(x+1)(41x^2-30x-26)<0$ on $[8/7,19/16]$, the function $p_0(x)/(x+1)^4$ is decreasing there, and
\[
 \Bigl(\frac\rho{\zeta+1}\Bigr)^4\le\frac{5p_0(8/7)}{243\,(15/7)^4}=\frac{121}{10935}<\Bigl(\frac{13}{40}\Bigr)^4 .
\]
Hence $\rho/u_S<(\zeta+1)/2$, and $D_3\le12(\zeta+1)^2/4+16(\zeta+1)-4\zeta^2-20\zeta-20=-(\zeta-1)^2\le0$.

Case $u_S<13/20$. Put $y_S:=e(S)/(3Ma)$. Since $d_S=\frac{3M}5(1-y_S)>0$, we have $0\le y_S<1$, $u_S=u_0(1-y_S)^{-1/2}$, $\rho/u_S=\zeta(1-y_S)^{1/2}$ and $\gamma_S=4-20y_S/(1-y_S)$. Substituting and using $(1-y_S)^{1/2}\le1-y_S/2$,
\[
 D_3\le4\zeta^2+12\zeta^2y_S+32\zeta(1-y_S)^{1/2}-20\zeta-20\le4\zeta^2+12\zeta-20+4\zeta(3\zeta-4)y_S .
\]
Since $\zeta<19/16<4/3$, the last term is $\le0$, and $4\zeta^2+12\zeta-20<4(19/16)^2+12\cdot19/16-20=-7/64$. Hence $D_3<0$.
\end{proof}

\subsection{Integration}
\begin{proposition}\label{prop:upper}
The following hold.
\begin{enumerate}
\item $\tau\le u_0\zeta$.
\item $70-8\int_0^\infty f(s)\,ds>130/21609$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $x\in\RR$ put $G_0(x):=560x^3-560x^5+\kappa x^7$ and $G_+(x):=G_0(x)+\frac{80}3(x-1)(x+6)x^3(2-x^2)$. Since $84Mu_0^2=560$ and $\nu u_0^4=400\nu/(9M^2)=\kappa$ by Corollary~\ref{cor:range}(c), we have $G(u_0x)=u_0^3G_0(x)$, and $G(u_0x)+\beta_5(x)U_{\max}(u_0x)=u_0^3G_+(x)$. A direct computation gives $G_+(x)=x^7(\kappa-\cK(x))$.

(a) Assume $\tau>u_0\zeta$. Then $B_{u_0\zeta}$ is big by Lemma~\ref{lem:tau}(a), and Theorem~\ref{thm:boucksom}(b), Proposition~\ref{prop:comparison}, $\beta_5(\zeta)\ge0$ and Lemma~\ref{lem:U} give $0<f(u_0\zeta)\le G(u_0\zeta)+\beta_5(\zeta)U_{\max}(u_0\zeta)=u_0^3G_+(\zeta)=0$, a contradiction. Hence $\tau\le u_0\zeta$.

(b) By (a) and Lemma~\ref{lem:tau}(b), $f=0$ on $[u_0\zeta,\infty)$. For $x\in\RR_{\ge0}$ put $f_0(x):=u_0^{-3}f(u_0x)$, so that $(f_0-G_0)(x)=u_0^{-3}\Psi(u_0x)$; for $x>1$ put $\eta(x):=7/x+168/(x\beta_5(x))$; and for $1<x<\tau/u_0$ put $U_0(x):=u_0^{-3}U(u_0x)$. By Lemma~\ref{lem:tau}(a), $\tau/u_0>1$. For $1<x<\tau/u_0$, Proposition~\ref{prop:ode}(a) gives $x(f_0-G_0)'(x)-7(f_0-G_0)(x)=168U_0(x)$, and Proposition~\ref{prop:comparison} gives $(f_0-G_0)(x)\le\beta_5(x)U_0(x)$ with $\beta_5(x)>0$. Hence $(f_0-G_0)'\ge\eta\,(f_0-G_0)$, i.e.
\[
 f_0'-\eta f_0\ge G_0'-\eta G_0=-\frac{42\,G_+(x)}{x(x-1)(x+6)} .
\]
For $\tau/u_0<x<\zeta$, $f_0(x)=0$ by Lemma~\ref{lem:tau}(b), and $G_+(x)=x^7(\cK(\zeta)-\cK(x))\ge0$ by Lemma~\ref{lem:zeta}(b), so the same inequality holds. Put $\phi(x):=(x-1)(x+7)/(x+6)$. Then $\phi\ge0$ on $[1,\zeta]$, $\phi(1)=0$, and $\phi'+\eta\phi=8$ on $(1,\zeta]$. Multiplying by $\phi$ gives $(\phi f_0)'-8f_0\ge(\phi G_0)'-8G_0$ on $(1,\tau/u_0)$ and on $(\tau/u_0,\zeta)$. The function $f_0$ is continuous on $[0,\infty)$ by Theorem~\ref{thm:boucksom}(a), and $\phi(1)=f_0(\tau/u_0)=f_0(\zeta)=0$ by Lemma~\ref{lem:tau}(b). Integrating over these intervals gives $-8\int_1^\zeta f_0(x)\,dx\ge\phi(\zeta)G_0(\zeta)-8\int_1^\zeta G_0(x)\,dx$.
Since $f_0=G_0$ on $[0,1]$ by Proposition~\ref{prop:globalnef}(b) and $\kappa=\cK(\zeta)$, we get
\[
 8\int_0^\zeta f_0(x)\,dx\le8\int_0^\zeta G_0(x)\,dx-\phi(\zeta)G_0(\zeta)=\frac{560}3\zeta^3(2-\zeta)(\zeta+1).
\]
For $x\in[1,6/5]$ put $\Upsilon(x):=70-\frac{35}{243}(\frac{800}3-\cK(x))x^3(2-x)(x+1)$. Since $f_0=0$ on $[\zeta,\infty)$ and $u_0^4=(800/3-\cK(\zeta))/1296$, we get $70-8\int_0^\infty f(s)\,ds=70-8u_0^4\int_0^\zeta f_0(x)\,dx\ge\Upsilon(\zeta)$. A direct computation gives $\Upsilon'(x)=\frac{35}{243}\cK'(x)\,x^3(x+1)\,p_1(x)/(x+6)$ with $p_1(x):=-9x^3+13x^2-5x+3$. Since $p_1'(x)=-27x^2+26x-5<0$ for $x\ge1$, we have $p_1(x)\ge p_1(6/5)=21/125$ on $[1,6/5]$. By Lemma~\ref{lem:zeta}(b), $\Upsilon'>0$ on $[1,6/5]$, and Lemma~\ref{lem:zeta}(c) gives $\Upsilon(\zeta)>\Upsilon(8/7)=130/21609$.
\end{proof}

\section{Proofs of the main results}\label{sec:proofs}
In this section, we prove Theorem~\ref{thm:main} and Corollary~\ref{cor:classification}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $X$ be a compact hyper-K\"ahler fourfold, and assume $e(X)\le96$. Use Notation~\ref{not:structure} with $\xi=\xi_1$, and Notation~\ref{not:E} with $h=[\omega_I]$. Proposition~\ref{prop:jet} gives $8\int_0^\infty f(s)\,ds\ge70$, and Proposition~\ref{prop:upper}(b) gives $8\int_0^\infty f(s)\,ds<70$, a contradiction. Hence $e(X)>96$. By Lemma~\ref{lem:parity}, $e(X)\in12\ZZ$, so $e(X)\ge108$. By Lemma~\ref{lem:salamon}(b), $48+12b_2(X)-3b_3(X)\ge108$, i.e.\ $b_2(X)\ge5+b_3(X)/4$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:classification}]
By Theorem~\ref{thm:main}, $b_2(X)\ge5$. Hence \cite[Theorem~1.1]{Baj26} applies to $X$, and (a) or (b) holds. By \cite[\S\S6--7]{Bea83}, $b_2(S^{[2]})=23$ for a K3 surface $S$ and $b_2(\Kum_2(S))=7$ for an abelian surface $S$. Since deformation equivalent compact complex manifolds are diffeomorphic by Ehresmann's theorem, (a) and (b) do not hold simultaneously.
\end{proof}

\end{document}